\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.25in,textheight=9.03in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,microtype}
\usepackage[unicode,hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\mix}{\mathrm{mix}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\secref}[1]{Section~\ref{#1}}

\date{2027-01-02}
\makeatletter
\let\PublicationDate\@date
\makeatother
\hypersetup{
  pdftitle={Mixing on the Critical Rays, Gaussian Cutoff in the Pure Phases, and the Coexistence Curve for Open PASEP},
  pdfauthor={Peiwei Wu and Qian Peng},
  pdfsubject={Worst-case total variation for open PASEP, \PublicationDate},
  pdfkeywords={open PASEP, mixing time, cutoff, reflected Brownian motion},
  bookmarksnumbered=true
}
\title{Mixing on the Critical Rays, Gaussian Cutoff in the Pure Phases, and the Coexistence Curve for Open PASEP}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}

\begin{document}
\maketitle

\begin{abstract}
On either critical ray of the open partially asymmetric simple
exclusion process (PASEP), the worst-case total variation mixing time has
order $n^{3/2}/v$ at every fixed accuracy, and there is no cutoff.
Here $n$ is the number of sites, $v=p-q$, and the rates $p>q>0$,
$\alpha,\beta>0$ and $\gamma,\delta\ge0$ are fixed. A clipped count
in the middle third retains information about the initial state at
every fixed positive multiple of this time scale. On the coexistence
line Shmalo~\cite{shmalo} proved diffusive mixing without cutoff.
His weak limits for the mass from the empty and full states and in
equilibrium give a lower bound equal to the distance from uniformity
of reflected Brownian motion started at an endpoint. We prove the
matching upper bound over all initial configurations at each time
$sn^2$, $s>0$, by equalizing nearby counts and then coupling the
remaining discrepancies. As $s\to\infty$, the leading exponential
has prefactor $2/\pi$. In the low- and high-density phases we
establish the mixing-time constant predicted by
Gantert, Nestoridi and Schmid~\cite[Conjecture~1.8]{gns} in this range
of rates. The cutoff profile is Gaussian on the $\sqrt n/v$ scale
in both the fan and shock regions, without Liggett's condition.
\end{abstract}

\section{Mixing at fixed boundary rates}\label{intro}

What information about the initial configuration can still be detected
at the mixing time? On a critical ray of the open PASEP, fluctuations
of order $\sqrt n$ in the middle third give a test at short times.
Can this test lose all its power at a finite multiple of $n^{3/2}/v$?
On the coexistence line the total count fluctuates on the scale of
the whole system. Knowing its law still leaves open whether the
arrangement of the particles gives a better test. In low density,
starting full, we look near the exit for the last excess particles.
We follow these three counts in turn.

\subsection{Parameters and distance}\label{model}

On $\{0,1\}^n$, the transitions on a bond are $10\to01$ at rate $p$
and $01\to10$ at rate $q$. At the left end particles enter at rate
$\alpha$ and leave at rate $\gamma$. At the right end they enter at
rate $\delta$ and leave at rate $\beta$. Both pairs of clocks act
when $n=1$. Throughout, the rates are fixed as $n$ grows and satisfy
\[
 p>q>0,\qquad \alpha,\beta>0,\qquad \gamma,\delta\ge0,\qquad v=p-q.
\]
The totally asymmetric case and reservoirs with $\alpha\beta=0$
are outside these hypotheses. For the transition semigroup $P_t$ and
the invariant law $\pi_n$, write
\[
 d_n(t)=\max_{\eta\in\{0,1\}^n}\|P_t(\eta,\cdot)-\pi_n\|_{\tv},
 \qquad
 t_{\mix}^{(n)}(\varepsilon)=\inf\{t\ge0:d_n(t)\le\varepsilon\}.
\]
Here $\|\mu-\nu\|_{\tv}=\sup_A|\mu(A)-\nu(A)|$. Cutoff means that
the ratio of the mixing times at any two fixed tolerances in $(0,1)$
tends to one. The strict inequality in~\cite[(2)]{gns} gives the
same infimum. For every $h>0$ the finite irreducible kernel $P_h$
is strictly positive, so its total variation contraction coefficient
is less than one. Thus $d_n(t)\le\varepsilon$ implies
$d_n(t+h)<\varepsilon$ even for $t=0$.

In the notation of Gantert, Nestoridi and Schmid~\cite{gns}, with
the drift written in the original time units, set
\[
 \kappa(s,t)=\frac{v-s+t+\sqrt{(v-s+t)^2+4st}}{2s},\qquad
 a=\kappa(\alpha,\gamma),\qquad b=\kappa(\beta,\delta).
\]
These are the larger roots of the corresponding quadratics
$s x^2-(v-s+t)x-t$. Evaluation at $1$ gives
\[
 a=1\ \Longleftrightarrow\ \alpha-\gamma=v/2,\qquad
 b=1\ \Longleftrightarrow\ \beta-\delta=v/2.
\]
Write $\ell=1/(1+a)$, $y=b/(1+b)$ and $j(u)=u(1-u)$.
The parameters $a,b$ specify the phase but do not determine the
speeds of the reservoirs. Constants in order estimates may depend on
all the rates divided by $v$ and on the tolerance.

\subsection{Three results in physical time}\label{results}

\begin{theorem}[Critical rays]\label{rays}
Fix $p>q>0$, $\alpha,\beta>0$ and $\gamma,\delta\ge0$.
If $a=1>b$ or $b=1>a$, then
\[
 t_{\mix}^{(n)}(\varepsilon)=\Theta_\varepsilon(n^{3/2}/v)
 \quad(0<\varepsilon<1),\qquad
 \liminf_{n\to\infty}d_n(sn^{3/2}/v)>0\quad(s>0).
\]
There is no worst-case cutoff.
\end{theorem}

\begin{theorem}[Coexistence]\label{coex}
Fix $p>q>0$, $\alpha,\beta>0$ and $\gamma,\delta\ge0$.
Suppose $a=b>1$. Put $r=1/(1+a)$, $w=1-2r$ and
$\lambda=\pi^2 v j(r)/w$. For every $s>0$,
\[
 \lim_{n\to\infty}d_n(sn^2)=\mathcal D(s)
 =\frac12\int_0^1
   \left|2\sum_{k\ge1}e^{-\lambda k^2s}\cos(k\pi u)\right|\,du .
\]
The empty and full starts each attain this limit. As $s\to\infty$,
$\mathcal D(s)=(2/\pi)e^{-\lambda s}+O(e^{-4\lambda s})$.
\end{theorem}

\begin{theorem}[Gaussian cutoff]\label{pure}
Fix $p>q>0$, $\alpha,\beta>0$ and $\gamma,\delta\ge0$.
Suppose $a>\max(1,b)$ or $b>\max(1,a)$. Set
\[
 a_*=\max(a,b),\qquad b_0=\max(1,\min(a,b)),\qquad
 r=\frac{1}{1+a_*},\qquad z=\frac{b_0}{1+b_0},
\]
\[
 w=1-2r,\qquad \Delta=j(z)-j(r),\qquad c=\frac w\Delta,\qquad
 \Sigma^2=(cw-2)j(r)+c(2z-1)j(z).
\]
Then $\Delta,\Sigma^2>0$. With $\Phi$ the standard normal distribution
function, for each $x\in\R$,
\[
 \lim_{n\to\infty}d_n\left(\frac{cn+x\sqrt n}{v}\right)
   =\Phi\left(-\frac{\Delta x}{\Sigma}\right).
\]
The full start attains the limit in low density, and the empty start in
high density. The cutoff window has order $\sqrt n/v$. For every fixed
$0<\varepsilon<1$ the limit of $t_{\mix}^{(n)}(\varepsilon)/n$ is
\[
 c_*=\frac{c}{v}=
 \frac{(a_*+1)(a_*-1)(b_0+1)^2}{v(a_*-b_0)(a_*b_0-1)} .
\]
\end{theorem}

Indeed $\Delta=(a_*-b_0)(a_*b_0-1)/((1+a_*)^2(1+b_0)^2)$.
In this range $c_*$ is exactly the constant in
\cite[Conjecture~1.8, (15)]{gns}. In high density their
$\hat a=\max(1,a)$ is $b_0$ here. Dividing all rates by $p+q$
gives $2p_{\mathrm{GNS}}-1=v/(p+q)$, and converting their times back
divides by $p+q$. Their formulation includes the totally asymmetric endpoint.
Theorem~\ref{pure} is for fixed positive backward rate and gives
no uniform limit as $q\downarrow0$, $v\downarrow0$ or the rates
approach coexistence. It covers the fan region $ab<1$, the shock region $ab>1$
and their common boundary within the two pure phases. At $b_0=1$,
the term from the opposite reservoir in $\Sigma^2$ vanishes.
No relation between the two reservoir speeds and the bulk rates
such as Liggett's condition is needed.

\subsection{Earlier results and the steps needed here}\label{previous}

\paragraph{Critical rays.}
Gantert, Nestoridi and Schmid~\cite[Conjecture~1.9]{gns} asked for
order $n^{3/2}$ and absence of cutoff throughout $\max(a,b)\le1$.
With unit right jumps, left injection and right removal only,
Schmid~\cite[Theorems~1.1--1.3]{schmid} proved the $n^{3/2}$ lower
bound for open TASEP with $\alpha,\beta\ge1/2$, an upper bound with
a logarithmic factor and the sharp order at the triple point.
In their paper on the circle, Schmid and Sly~\cite[Theorem~5.12,
(5.64)]{ss} also sketch the log-free upper bound for this open
segment. Ferrari and Schmid~\cite[Theorem~1.1]{fs} treat open ASEP
in the triple-point window under (1.6), (1.7) and (1.10) of that
paper. Both effective parameters approach one there, excluding a
fixed noncritical opposite end.

At the triple point with positive boundary rates,
\cite[Theorems~1.1--1.2]{curve} gives the limiting distances from
the two extreme starts and their recovery from block counts. Our
companion paper~\cite[Theorems~1--2]{interior} treats the worst case
at the triple point, including non-Liggett rates, and in the strict
maximal-current interior. Its short-time lower bound already covers
the rays, and its proof uses a doubling argument. We recall the
product-current, entrance and stationary estimates and the short-time
test in Sections~\ref{upper} and~\ref{short}.

The stationary current on a ray exceeds $v/4$ by $v/(8n)+O(n^{-2})$.
Moving into the strict interior replaces the coefficient $1/8$ by
$3/8$. Over time $n^{3/2}/v$ this difference accounts for order
$\sqrt n$ crossings, enough to clear the discrepancies left after
entrance from the two extremes. To detect memory at twice the
observation time we use a transfer matrix of Lazarescu~\cite{laz}
with its columns permuted by particle-hole exchange. Its limiting
pair consists of a Brownian meander with opposite copies of the same
Brownian noise added to it, after scaling. The strict covariance
inequality in \secref{persistence} makes the doubling argument work
on the ray, without a limit theorem for the dynamical semigroup.
The existence of a limiting distance curve on the rays remains open.

\paragraph{Coexistence.}
Shmalo~\cite[Theorems~1.1--1.2]{shmalo} answered the question of
Gantert, Nestoridi and Schmid~\cite[Question~1.10]{gns} on the order
of mixing and cutoff on the coexistence line. He proved diffusive
mixing without cutoff and identified the leading small-tolerance
coefficient. His density parameters
$a,b$ correspond to our $r,1-r$, with right rate one and backward
rate $q/p$.
A separate paper~\cite[Theorem~1]{quadratic} gives an explicit
quadratic upper bound under Liggett's condition.

The common-arrow meeting time from the extremes gives the Brownian
range upper bound in~\cite[(1.3)]{shmalo}. The lower bound displayed
there is $\tfrac12 e^{-\lambda s}$. His weak limits for the mass
from the two extremes and in stationarity already give the full
endpoint heat-kernel lower bound by testing against continuous
functions. After rescaling the mass interval to $[0,1]$, the
reflected generator is $(v j(r)/w)\partial_u^2$.

To match this bound we must control all initial words, including
those whose discrepancy marks are unsorted. In \secref{coexistence}
we bound the joint probability that two words of equal mass still
differ after a linear time interval and that neither has experienced
an exceptional boundary deletion.
A predictable change of the injection rate brings nearby counts
to exact equality. Matching counts in short intervals then gives
the upper bound on the full configuration space. The first cosine
mode of the resulting curve yields the prefactor $2/\pi$.

\paragraph{Pure phases.}
Gantert, Nestoridi and Schmid~\cite[Theorem~1.5]{gns} established
linear pre-cutoff. For unit right jumps and $q=\gamma=\delta=0$,
Elboim and Schmid~\cite[Theorems~1.1--1.2, (1.3)--(1.4)]{es}
proved cutoff with its leading constant in the pure phases and
quadratic mixing without cutoff on the coexistence line. For the
partially asymmetric process the ends of the discrepancy list
must be observed at different times. In \secref{ballistic} we locate
the maximum input difference near the time of one characteristic
crossing. The output difference is measured at the testing time.
After cancellation, the two independent reservoir noises give the
variance $\Sigma^2$. A suffix count detects surviving discrepancies
and supplies a matching lower bound.

\paragraph{Related observables.}
With one open end and the other closed, He and
Schmid~\cite[Theorem~1.1]{he} obtain a Gaussian profile in their
low-density regime. On a closed segment the particle count is fixed.
Henriquez Bernal and Nejjar~\cite[Theorems~2--3]{hn} give profiles
there for two particular starts. With two open ends,
Wang~\cite[Theorem~1.1, (1.2)]{wang} studies joint heights from the
empty configuration. Both reservoirs are tuned in the fixed-bias
scaling of (13.1) in that paper. In open TASEP, Liao, Yang and
Zhang~\cite[Theorem~1.21, Lemma~2.3]{lyz} study a height limit at
the triple point and use a tilted matrix intertwining.

For the stationary law, Schmid and Yang obtain product approximations
in the shock region under Liggett's condition~\cite[Theorem~1.6]{shock}
and in the pure phases of the fan region for general rates~\cite[Theorem~1.6]{fan}.
Under Liggett's condition their coexistence interface is within
$O(1/n)$ of uniform in total variation~\cite[Theorem~1.1]{line}.
Wang, Weso{\l}owski and Yang~\cite[Theorem~1.6]{wwy} give the
stationary random-interface limit subject to their exclusion
$ABCD\notin\{q^{-k}:k\ge0\}$ in their notation. The linear
pre-cutoff results for a fixed number of light particles concern
the shock region under Liggett's condition~\cite[Theorem~1.9]{shock}
and the pure phases in the fan under the hypotheses of
\cite[Theorem~1.6]{light}. Our distance concerns the evolving one-species
word from an arbitrary start.

Product shocks on the line were studied by Belitsky and Sch\"utz~\cite{bs}.
On an open segment, special density and boundary relations allow a
shock to follow a random walk~\cite[Section~3.1, (18)--(21)]{kjs}.
See also Sch\"utz~\cite[Theorems~3.2--3.3]{schutz}. For reservoir
densities $r<z$ the product-step condition $pr(1-z)=qz(1-r)$
corresponds to $ab=p/q$ when $r=\ell$ and $z=y$. At coexistence
the interior walk rates then suggest the diffusivity $vj(r)/w$.
The rates at the walls can differ, and closure for these special
initial laws leaves the maximum over all words undetermined.
The coefficient $\pi^2v/(a-a^{-1})=\lambda$ also occurs in the
slow relaxation mode of de Gier and Essler~\cite[(3.4)]{ge}.
A spectral rate alone does not give the total variation prefactor.

We begin with the common arrows. They turn the disagreements between
two ordered chains into a list whose ranks can be followed even as
particles enter or leave. Finite checks of the resulting identities
are described in \secref{finite}.

\section{The graphical construction and discrepancy ranks}\label{basic}

Except where we explicitly return to physical time, we divide \emph{all}
rates by $v$ and reuse their letters. Thus $p-q=1$ in the proofs, and
a normalized time $t$ corresponds to physical time $t/v$. Set
\[
 \theta=q/p,\qquad A(u)=u+\frac{\gamma u}{1-u},\qquad
 B(u)=1-u+\frac{\delta(1-u)}{u}\qquad (0<u<1).
\]
When $\ell<1$ and $y>0$ we have $\alpha=A(\ell)$ and $\beta=B(y)$,
respectively. The endpoint $\ell=1$ requires $\gamma=0,\alpha\ge1$,
and $y=0$ requires $\delta=0,\beta\ge1$. We use the actual rates in
these endpoint cases. Generic constants $C,c$ may change from line to line.

\subsection{Order, heights and product laws}\label{heights}

A configuration is a binary word. Independent Poisson clocks sort
each bond increasingly at rate $p$ and decreasingly at rate $q$.
The boundary clocks set the end bits to 1 at rates $\alpha,\delta$
and to 0 at rates $\gamma,\beta$, respectively. Coupled chains share
clocks up to the smaller rate of each type, with independent clocks for
the excess. The coupling preserves occupation order when births increase and deaths decrease.
Reflecting the segment and exchanging particles with holes interchanges
the two reservoirs, swapping $a,b$ as well as $\gamma,\delta$. Irreducibility follows by emptying to the
right and filling from the left, farthest desired site first.

Write $M$ for total mass, $J,I$ for left net input and right net output, $J_i$ for
rightward current across cut $i$ including $J_0=J,J_n=I$. Then $M_t-M_0=J-I$. With
$h_i=J_i-\sum_{k\le i}\eta_k(0)$ the slopes $h_{i-1}-h_i$ are the bits at time
$t$. A right or left arrow replaces $h_i$ respectively by
\[
 \min(h_{i-1},h_{i+1}+1),\qquad \max(h_{i-1}-1,h_{i+1}).
\]
If a boundary clock assigns the bit $\xi$, set $h_0=h_1+\xi$ at the left end or
$h_n=h_{n-1}-\xi$ at the right end. These maps preserve order and commute with
translations. This gives sup norm contraction in initial heights. Increasing
forward rates or reducing reverse rates at either reservoir raises heights.
In particular, replacing both cut bonds of an internal segment by
reservoirs with forward rate $p$ and zero reverse rate bounds every
current from above for the same initial bits. Indeed, every actual
forward crossing uses a rate-$p$ arrow. The comparison uses common heights at time
zero up to a vertical translation. With identical left clocks, the lower
configuration in occupation order has greater or equal $J$, and with identical
right clocks the upper has greater or equal $I$. Each difference of this type
counts deletions.

Denote by $X^{u,z}$ the chain with forward rates $A(u),B(z)$ and fixed reverse
rates $\gamma,\delta$. The product law $\nu_u$ of Bernoulli bits of mean $u$ is
invariant for $X^{u,u}$. After division by the product weight the bulk balance is
$\eta_n-\eta_1$ and boundary terms are $\eta_1-u,u-\eta_n$. Mean currents are $t
j(u)$.

\subsection{Discrepancy ranks and an erasure estimate}\label{ranks}

For three coupled configurations $L\le M'\le H$, label the sites where
$L$ and $H$ disagree by consecutive integer ranks from left to right in
\[
 (e,f],\qquad e=J_L-J_H,\qquad f=e+|H|-|L|,
\]
where $|H|$ and $|L|$ denote particle counts and the initial left endpoint is
zero. Mark each rank with the bit of $M'$. Left changes move $e$ only and right
changes move $f$ only. On an outer discrepancy next to a common bit the mark
follows the discrepancy. On two adjacent outer discrepancies the marks sort at the
original rates.

The \emph{outer schedule} records the initial states, all ring times
and locations, the boundary channels and the directions of bulk sorts
except those on pairs of adjacent discrepancies. At such a pair the
outer words read $00$ and $11$. Neither word uses the direction, so even
given the complete schedule these directions are independent coins
with probabilities $p/(p+q),q/(p+q)$. Several middle copies between
the same outer chains use the same hidden coins.

The next estimate is due to Shmalo~\cite[Lemma~3.1]{shmalo}, with
the original rank argument in~\cite[Lemma~5]{quadratic}. Its conditional
form allows the terminal rank to depend on the schedule.

\begin{lemma}[One-sided erasure]\label{erase}
Suppose all initial ones have ranks at least $k$. New ranks carry
zeros, and boundary operations on existing ranks only delete marks
or reset them to zero. At each scheduled step,
\begin{equation}\label{eq:1}
 \Pr(\text{a one at rank }\le i\mid\text{schedule})\le \theta^{k-i}/(1-\theta),\quad i<k.
\end{equation}
\end{lemma}
\begin{proof}
Let $S_i$ count ones in ranks $(e,i]$, with zeros outside the list.
Exponentiating the prefix count makes a biased sort act linearly on
conditional means. At a sort at $i$ the mean of $F_i=\theta^{-S_i}-1$
becomes $(F_{i-1}+\theta
F_{i+1})/(1+\theta)$, including equal bits. Other coordinates do not change.
Deletions cannot raise any coordinate. Initially $F_i\le\theta^{k-1-i}$, a fixed
point of this averaging. Apply Markov's inequality. Reflection and complementation
give the corresponding bound for zeros traveling to high ranks. One may intersect the estimate with
any schedule event or bound an event by an encompassing schedule event before
applying~\eqref{eq:1}.
\end{proof}

\section{Upper bound on the critical rays}\label{upper}

By reflection it suffices to treat $a=1>b$. Put $T=n^{3/2}$.
The proof of the upper bound in Theorem~\ref{rays} has two steps.
First the extreme configurations enter a band of width $O_{\Pr}(\sqrt n)$
in particle count. We then compare the stationary chain on the ray
with a strictly faster reservoir to remove the remaining discrepancies.
The uniformity in reservoir speeds in the next estimate allows us
to keep both reverse rates throughout.

\subsection{Current variance in a product equilibrium}\label{current}

\begin{lemma}\label{productvariance}
For a stationary product chain $X^{u,u}$, uniformly in $3/8\le u\le5/8$
and bounded reverse rates, we have for all $t\ge0$
\begin{equation}\label{eq:2}
 \Var J(t)+\Var I(t)
 \le C[n+t(|1-2u|+n^{-1/2})].
\end{equation}
\end{lemma}

\begin{proof}
A boundary jump affects later currents through the discrepancy left
by that jump. We reduce the variance estimate to the probability that
this discrepancy crosses the system. Place a single discrepancy at
$i$ in product background off $i$ and
write $P_{ij}(t)$ for its probability of being at $j$. Conditioning bit $i$
identifies this with $\Cov(\eta_i(0),\eta_j(t))/j(u)$. With $b_u=u/(1-u)$, put
\[
 c_L=\alpha+\gamma,\quad c_R=\beta+\delta,\qquad
 \hat c_L=\alpha/b_u+\gamma b_u,\quad
 \hat c_R=\beta b_u+\delta/b_u.
\]
The probabilities of crossing to the opposite end from 1 and $n$ are
\[
 H_L=c_R\int_0^\infty P_{1n}(s)\,ds,\qquad
 H_R=c_L\int_0^\infty P_{n1}(s)\,ds.
\]
Absorption is certain by a common emptying sequence. At a boundary jump the signed
post-jump intensity divided by stationary weight is $(\alpha/b_u)\eta_1-\gamma
b_u(1-\eta_1)$ at the left or $\beta b_u(1-\eta_n)-(\delta/b_u)\eta_n$ at the
right. Pair with the drift of the later jump. For instance the left autocovariance
density off the diagonal at lag $s>0$ is $-j(u)\hat c_L c_L P_{11}(s)$. The
diagonal intensity is $\alpha(1-u)+\gamma u$. Integrating, the long-time variance
per unit time at either end is
\[
 \sigma^2=j(u)(2u-1+2\hat c_L H_L)=j(u)(1-2u+2\hat c_R H_R).
\]
For the first expression, divide the diagonal intensity by $j(u)$ and subtract
$2\hat c_L(1-H_L)$, the integrated off-diagonal contribution divided by $j(u)$.
The result is $2u-1+2\hat c_L H_L$. The right computation follows by reflection.
The two variance rates agree because $J-I$ is bounded at fixed $n$. The cross covariance
equals
\[
 j(u)\int_0^t(t-s)(\hat c_L c_R P_{1n}(s)+\hat c_R c_L P_{n1}(s))\,ds .
\]
Removing the factor $1-s/t$ and extending the integration to infinity shows that
the cross covariance is at most $t j(u)(\hat c_L H_L+\hat c_R H_R)=t\sigma^2$.
Since $\Var (J-I)\le4nj(u)$, it suffices to bound $\sigma^2$.

\smallskip
\noindent\emph{Zero reverse rates.}
We use the matrix product algebra of Derrida, Evans, Hakim and
Pasquier~\cite{dehp} in its oscillator form~\cite{bece,usw}.
For $\gamma=\delta=0$ take $D=1+d,E=1+e'$ with $de'-\theta e'd=1-\theta$. Evaluate
words by normal ordering to $(e')^i d^k$ and substituting
$(\alpha^{-1}-1)^i(\beta^{-1}-1)^k$. This terminates by length and inversions,
with disjoint first reductions commuting. Write $Z_m$ for the evaluation of
$(D+E)^m$. The word weights divided by $Z_m$ are invariant whenever defined.
Indeed $pDE-qED=D+E$ gives the bond balance $\widehat X_i X_{i+1}-X_i\widehat
X_{i+1}$ for $X_i=D,E$ according as the bit is 1,0, with $\widehat D=-1,\widehat
E=1$. The ends cancel the telescope by the left relation $\alpha E-\gamma D=1$ and
right relation $\beta D-\delta E=1$ in boundary evaluation. The flux is
$Z_{m-1}/Z_m$. The same calculation applies to any realization of these relations.

At the product rates $Z_m=j(u)^{-m}$. Reading from the right, weight each normal
term by its value and normalize after each step. Its exponent $i$ is a walk from 0
with up probability $(1-u)^2$, down probability $u^2(1-\theta^i)$, otherwise
holding, by commuting $d$ past $(e')^i$. Differentiating the weights gives
$\partial_\alpha\log Z_m=-\E i_m/j(u)$ with $\beta$ held fixed. Thus the flux
derivative is $\E(i_n-i_{n-1})$. It is also $(1-u)H_L$ by adding an infinitesimal
stream of births and observing the opposite current. More explicitly,
differentiate the invariant equation, invert minus the generator on centered
functions by integrating the semigroup, and use the single-bit coupling for the
right drift.

The walk is stochastically increasing in time by monotone common attempts and its
drift $1-2u+u^2\theta^i$ is decreasing. Hence the derivative is at most $\E
i_n/n$. The squared walk has expected one-step increase at most $C+2|1-2u|\E i_m$
since $i\theta^i$ is bounded. By stochastic monotonicity, summing to time $n$
gives
\[
 (\E i_n)^2\le\E i_n^2
 \le Cn+2n|1-2u|\E i_n .
\]
Solving the quadratic gives $\E i_n/n\le C(n^{-1/2}+|1-2u|)$
and hence~\eqref{eq:2} at zero reverse rates.

\noindent\emph{Changing a reservoir speed.}
To recover both reverse rates while controlling the variance, we vary
one reverse speed at a time at fixed $u$, adjusting the forward rate
to retain the product law. In directed channel
notation let $w$ be the rate, $d_0$ the signed left input, $\nabla
f=f(\text{end})-f(\text{start})$. Denote summation weighted by the starting
stationary probability by $[\cdot]$. Let $L$ be the generator and $j_0,j_0^*$ the
left drifts forward and in time reversal, with increments reversed on reversed
channels. Solve
$Lf=j(u)-j_0$, $L^*g=-j(u)-j_0^*$ with mean zero. Compensating by the bounded
endpoint difference of $f$ gives $\sigma^2=[w(d_0+\nabla f)^2]$, and reversal
gives the same with $g$. With primes for speed derivatives,
\[
 (\sigma^2)'=[w'(d_0+\nabla f)(d_0+\nabla g)] .
\]
Indeed $[w(d_0+\nabla f)\nabla h]=\langle L^*(g-f),h\rangle$ by expanding the two
endpoints. Insert $h=f'$ and $Lf'=-j_0'-L'f$. The stationary product law is
unchanged, so the derivative of the quadratic expression is
\[
 [w'(d_0+\nabla f)^2]+2\langle g-f,Lf'\rangle.
\]
The second term is $-2[w'(g-f)(\mathrm{start})(d_0+\nabla f)]$. Exchanging start
and end in one copy of this term uses detailed balance of $w'$ and antisymmetry of
$d_0+\nabla f$. This gives $[w'\nabla(g-f)(d_0+\nabla f)]$ and proves the formula.
On each affected undirected pair the ratio of added to original total stationary
traffic is bounded, since the denominators are $\alpha(1-u)+\gamma u$ or $\beta
u+\delta(1-u)$ and the numerators $2u$ or $2(1-u)$. Cauchy-Schwarz gives
$|(\sigma^2)'|\le C\sigma^2$. Integration proves~\eqref{eq:2}, also from zero
since the finite centered systems are nonsingular there.
\end{proof}

\subsection{The stationary current on a ray and in the interior}\label{stationary}

\begin{lemma}\label{flux}
For a fixed chain on the ray or in the strict interior $a,b<1$, the stationary
flux $j_n$ and prefix fluctuation $R(\eta)=\max_{i\le n}|\sum_{k\le
i}(2\eta_k-1)|$ satisfy
\begin{equation}\label{eq:3}
 j_n=1/4+\begin{cases}1/(8n)&\text{ray},\\3/(8n)&\text{strict interior}\end{cases}
 +O(n^{-2}),\qquad \E R^2\le C n.
\end{equation}
\end{lemma}
The prefix estimate in~\eqref{eq:3} also follows from Schmid and
Yang~\cite[Theorem~1.7]{fan}. Their sub-Gaussian bound about half
occupancy holds for arbitrary nonempty sets when $a,b\le1$ and
$ab<1$, including both rays. Pad the centered sequence with zeros
to the next power of two. A union bound over the $2^k$ dyadic blocks
at level $k$ followed by tail integration bounds the $L^2$ norm of the
largest absolute block sum by $C\sqrt{(k+1)n2^{-k}}$. Each prefix
uses at most one block at each level. Summation gives $\|R\|_2\le C\sqrt n$.

\begin{proof}
We give a direct argument for both estimates, since we also need
absolute bounds on the path weights. By reflection we may take the
left end critical on a ray. The left vector then no longer decays.
This change of boundary condition alone lowers the coefficient of
$1/n$ in the stationary flux. The smaller coefficient allows us to use
an ordinary one-species chain for the comparison in \secref{crossings}.

Let $P_k=\prod_{i=1}^k(1-\theta^i)$, $P_0=1$, and
$Q(z)=\prod_{i\ge0}(1-z\theta^i)$. On indices $k\ge0$ take
$d_{k,k+1}=\sqrt{1-\theta^{k+1}}$ with other entries zero, $e'=d^\mathsf T$. The
left vector is $w_k=h_k(a,c)/\sqrt{P_k}$ where $c$ is the negative or zero partner
root and
\[
 h_k(a,c)=\sum_{i=0}^k\frac{P_k a^i c^{k-i}}{P_i P_{k-i}} .
\]
The right column $z$ uses $b$ and its partner $d_-$ instead. The generating series
$\sum h_k x^k/P_k=1/(Q(ax)Q(cx))$ follows from $\sum x^k/P_k=1/Q(x)$ by
multiplication by $1-x$ and iteration. Hence
$h_{k+1}=(a+c)h_k-ac(1-\theta^k)h_{k-1}$, giving the two boundary relations. Both
partner roots are greater than $-1$ by the quadratic at $-1$. Strict vectors decay
exponentially. At $a=1$, $w_k$ tends to $1/(\sqrt{P_\infty}Q(c))$ with
exponentially small error by the formula for $h_k$. All fixed word products
converge absolutely.

Write $C=D+E$. To evaluate $Z_n=w C^n z$ put $H_k(x)=h_k(e^{ix},e^{-ix})$ for
$0\le x\le\pi$. The recurrence gives $2\cos x\,H_k=H_{k+1}+(1-\theta^k)H_{k-1}$.
The functions $H_k/\sqrt{P_k}$ are orthonormal in the probability measure
proportional to $|Q(e^{2ix})|^2dx$. Indeed the Laurent coefficients of
$Q(y)Q(\theta/y)$ are proportional to $c_j=(-1)^j\theta^{j(j-1)/2}$ by replacing
$y$ by $\theta y$. Thus the density has coefficients proportional to
$c_j-c_{j+1}$. Odd means vanish by symmetry. For $H_{2m}$, $m>0$, the sums with
$c_{i-m}$ and $c_{i-m+1}$ vanish by the finite expansion
\[
 \prod_{j=0}^{2m-1}(1-x\theta^j)
   =\sum_{i=0}^{2m}\frac{P_{2m}c_i x^i}{P_i P_{2m-i}}
\]
at $x=\theta^{-m},\theta^{1-m}$, obtained by induction. Moving multiplication by
$2\cos x$ between factors now gives orthogonality and the norms by recurrence.

The transform of $w$ is
\[
 W(x)=\sum_k h_k(a,c) H_k(x)/P_k
 =\frac{Q(ac)}{|Q(ae^{ix})Q(ce^{ix})|^2}
\]
for $a<1$. To check it multiply the two series $\sum
H_i(x)t^i/P_i=1/|Q(te^{ix})|^2$ at $t=a,c$ and collect terms using
\[
 H_iH_j=\sum_{k=0}^{\min(i,j)}
 \frac{P_iP_j H_{i+j-2k}}{P_k P_{i-k}P_{j-k}} .
\]
For the last identity use induction in $j$ and the recurrence for $H_j$.
The coefficients $A(i,j,k)$ of $H_{i+j-2k}$ satisfy
\[
 \begin{aligned}
 A(i,j+1,k)={}& A(i,j,k)+(1-\theta^{i+j-2k+2})A(i,j,k-1)\\
              &-(1-\theta^j)A(i,j-1,k-1),
 \end{aligned}
\]
with out-of-range terms zero. Write $Z(x)$ for the right transform. Then $Z_n$
integrates $(2+2\cos x)^n W(x)Z(x)$ in this measure. Pass to $a=1$ by taking
$a\uparrow1$ at fixed $c$. The factors $|1-e^{2ix}|^2/|1-ae^{ix}|^2$ are uniformly
bounded near this limit, and the word sums converge by boundedness at the left and
exponential decay at the right.

The resulting density is positive with an even expansion at zero beginning with a
positive constant on the ray or a positive multiple of $x^2$ in the interior. In
particular all normalizations are positive and the algebra gives the invariant
probability even with signed endpoints. Putting $x=y'/\sqrt n$ gives
$4^{-n}Z_n=n^{-\nu}(c_0+c_1/n+O(n^{-2}))$, with $\nu=1/2,3/2$ respectively and
$c_0>0$. This follows by expanding $2\log\cos(x/2)=-x^2/4-x^4/96+O(x^6)$ up to
$y'=n^{1/12}$ with error bounded after integration by $O(n^{-2})$ using Gaussian
moments. The remaining integral is exponentially small in $n^{1/6}$.
Taking the ratio gives the flux part of~\eqref{eq:3}, including the
strict-interior correction of~\cite[(61)]{interior}. Retaining the
$c_1/n$ term controls the error in this ratio.

For the path bound take absolute endpoint weights. After division by $4^n$ the
matrix paths are bounded by a symmetric lazy walk with step probabilities
$1/4,1/2,1/4$ killed at $-1$. On moves the spin is the step, on holds it is a
fresh fair sign. Its killed kernel is
\[
 K_m(i,k)=f_m(k-i)-f_m(k+i+2),\qquad f_m(h)=4^{-m}\binom{2m}{m+h},
\]
by reflection. Thus $K_m(i,k)\le C(i+1)(k+1)(m+1)^{-3/2}$ and survival is at most
$C(i+1)/\sqrt{m+1}$, by telescoping consecutive differences $f_m(h)(2h+1)/(m+h+1)$
for $h\ge0$.

In the interior, for the first half of the path, bound the remaining kernel this
way and change measure by $(X_{\lfloor n/2\rfloor}+1)/(i+1)$ on surviving walks
from $i$. This is a probability change by harmonicity. The transformed $X+1$ is a
nonnegative submartingale for which the conditional expected increment of
$(X+1)^2$ is $3/2$. The maximal second moment is at most $4((i+1)^2+3n/2)$.
Reverse the other half.

On the ray read from the right. For the surviving maximum $V=\max(X_j+1)$,
$\E_i[V^2\mathbf1_{\mathrm{alive}}]\le C(i+1)(i+1+\sqrt n)$. To see this, under
the same transform the event of hitting $m$ costs $(i+1)/m$ in the original law
and has transformed probability at most $\min(1,4((i+1)^2+3n/2)/m^2)$. Sum these
tails. The flat signs contribute at most $4n$ conditionally in either case.
Summing the endpoint weights and dividing by the normalization
proves~\eqref{eq:3}, including bounded total variation of the normalized absolute
path expansions.
\end{proof}

\subsection{Entrance from the extreme configurations}\label{entrance}

Our aim is to bring the full and empty chains within order $\sqrt n$
of a stationary copy in particle count. The comparison density will
approach $1/2$ in stages. To control the error at each stage we need
a flux estimate for the comparison chain at a density depending on $n$.

For a stationary ray or strict-interior chain $S$ we have
\begin{equation}\label{eq:4}
 \E(t/4-I_S(t))_+^2\le C n,\qquad 0\le t\le 32 T.
\end{equation}
Lowering the forward rates to the half-density product rates with
the same reverse rates gives a current lower bound. Height contraction
permits replacement of the initial word by a fair sample. The cost has second
moment $O(n)$ by~\eqref{eq:3} and the fair maximal inequality, and~\eqref{eq:2}
applies. The same holds at the left or any cut by conservation and~\eqref{eq:3}.

\paragraph{A comparison above half density.}
We give a stationary comparison for the upper extreme, valid also in the reflected
orientation. Choose $A_0\ge\max(\alpha,p)$, $a_0=A_0^{-1}-1\in(-1,0)$, $u=1/2+h$,
$b'=u/(1-u)$, $0<h\le h_0\le1/8$ so small that $b'\max(|a_0|,\theta)<1$ uniformly.
The comparison chain $W$ has left rates $A_0,0$ and right rates $B(u),\delta$. For
$h\sqrt n\ge1$,
\begin{equation}\label{eq:5}
 0\le j_n^W-j(u)\le C/(h n^{3/2}),\qquad
 \E|M_W-n/2|^2\le C(nh)^2 .
\end{equation}
Here is a derivation. The left vector is $w_i=a_0^i/\sqrt{P_i}$ and the right
vector satisfies $z_i=c_z (b')^i+O(\rho^i)$ for some fixed $\rho<1$,
$c_z=1/(\sqrt{P_\infty}Q(-d'/b'))$, $d'=\delta/(u+\delta)$. This follows by
expanding $h_i(b',-d')$ and using $P_i/P_{i-k}=1+O(\theta^{i-k})$ with the two
geometric tails. Put $\lambda=2+b'+1/b'=1/j(u)$. The vector
$F_i=h_i(b',1/b')/\sqrt{P_i}$ is positive, $CF=\lambda F$, and $F_i/(b')^i\to
c_F=1/(\sqrt{P_\infty}Q((b')^{-2}))$ for each fixed $h$. Therefore
\[
 Z_m/\lambda^m\longrightarrow (c_z/c_F)wF
 =\frac{Q((b')^{-2})}{Q(-d'/b')Q(a_0 b')Q(a_0/b')}\ge c h .
\]
Indeed the error $z-(c_z/c_F)F$ off a finite set is bounded in absolute value by
an arbitrarily small multiple of $F$ and the finite part costs
$O_h((4/\lambda)^m)$ by the row sums. Sum the series for $wF$ as
in \secref{stationary}.

All $Z_m$ are positive. At zero this follows from $1/(Q(a_0 b')Q(-a_0d'))$. If a
first normalization vanished all signed word weights would vanish by
irreducibility, contradicting their unnormalized boundary current $Z_{m-1}$. The
normalized current is positive by the birth-only left boundary. Comparison with
product rates $u,0$ at the left gives $j_m^W\ge j(u)$, hence $Z_m/\lambda^m$
decreases to its limit. The entries of $(\lambda-C)z$ decay exponentially
uniformly by the expansion of $z$. Applying the killed kernel estimate
of \secref{stationary} to $w C^{n-1}(\lambda-C)z/(\lambda Z_n)$ proves the current
bound.

For the mass bound absorb $(b')^{X_n-X_0}$ into walk transitions, now
$b'/\lambda,2/\lambda,1/(b'\lambda)$ for up, hold, down. The starting weights are
bounded by $C|w_i|(b')^i$. Drift is $2h$. Survival through $k$ is at most
$C(i+1)(h+(k+1)^{-1/2})$. Indeed the eventual hitting probability is
$(b')^{-2(i+1)}$ by the two-barrier recurrence. On hitting, the path law is that
with up and down interchanged, by the constant likelihood ratio up to first hit.
Its survival is bounded by that of the symmetric walk with the same holding
probability, using reflection conditional on the binomial number of moves
(probability of a move at least $1/2$).

Write $m_s(k)$ for surviving moments of $(X_k+1)^s$. With $L_0=\sqrt n+nh$ we have
$\sum_{k<n}m_0(k)\le C(i+1)L_0$, $\Delta m_1=2h m_0$, $\Delta m_2\le4h m_1+m_0$.
Thus $m_2(n)\le C(i+1)^2 L_0^3/n$ using $n\le L_0^2$ and $h\le L_0/n$. Add the
flat-sign variance at most $n m_0(n)$ and starting displacement, sum the weights
and divide by $ch$. This proves~\eqref{eq:5}.

\paragraph{The successive comparisons.}
We run the top $U$ and bottom $D_0$ with $S$ between them. At a stage
with $y'=h\sqrt n\ge1$ we couple a stationary $W\ge S$ and a stationary
product $P\le W$ with rates $u,0$ at the left and the same right rates
as $W$. Time averaging the coupled chains and conditioning on $S$ at
the stage start gives the ordered sample. Neither
the pair $U,W$ nor the pair $S,P$ needs to be ordered initially. The future arrows
are fresh. Set $t=32T(y')^{-1/3}$, $L'=\sqrt n(y')^{5/3}$, so $th^2=32L'$.

Call a site with $U=1,W=0$ positive and the opposite disagreement negative. If any
positive survives until the end of the stage then
\[
 I_S(t)-I_W(t)\le M_U(0)-M_S(0)+M_W(t)-M_S(t).
\]
Only negative differences can be created. Opposite signs cannot pass on sorting,
and a surviving positive prevents right-created negatives from escaping left.
Hence $J_U-J_W$ is at most the initial number of negatives, since left-created
negatives escaping there only cancel their creation. Adding the initial signed
mass difference gives at most $M_U(0)-M_S(0)$. Now use conservation and $I_U\ge
I_S$.

With probability at least $1-C(y')^{-4/3}$ we have simultaneously
\[
 I_S\ge t/4-L',\quad I_P\le tj(u)+L',\quad
 I_W-I_P\le L',\quad M_W(t)-M_S(t)\le L'.
\]
These follow respectively from~\eqref{eq:4},~\eqref{eq:2}, Markov's inequality on
a nonnegative variable of mean at most $Ct/(hn^{3/2})$,
and the mass bounds in~\eqref{eq:3} and~\eqref{eq:5}. On this event
$I_S-I_W\ge th^2-3L'=29L'$. If the starting excess is at most $4L'$,
the survival inequality gives $I_S-I_W\le5L'$ whenever a positive
discrepancy remains. Hence none survives and the new excess is at most $L'$.

Halve $h$ successively from $h_0$ until the last $y'\ge z$ for a fixed large $z$.
Initially $4L'\ge n$ for large $n$, and $2^{5/3}<4$. The geometric sum of times is
less than $160T$, the error at most $C z^{-4/3}$. The excess over $S$ is
nonincreasing under the common clocks. Apply reflection for the lower extreme. The
argument uses only the weak inequalities for the forward rates and therefore
applies in the strict interior too.

The estimates also allow $z$ to grow up to $h_0\sqrt n$. For $1\le z\le h_0\sqrt
n$, stopping at the last $y'\ge z$ gives a bound $C\sqrt n\, z^{5/3}$ for the
remaining excess at $160T$ outside probability $Cz^{-4/3}$. In particular at
$160T$ the number $M_U-M_{D_0}$ divided by $\sqrt n$ is tight. All the stage
estimates use unconditional marginals, so no stationarity conditional on past
success is required.

\subsection{A second moment by spatial subdivision}\label{subdivision}

A first-moment estimate for each of three independent comparison
currents gives a cubic tail for their minimum. This yields the
second moment needed to turn the mean current advantage into a
positive probability of clearing the discrepancies.

\begin{lemma}\label{secondmoment}
For a fixed stationary ray or strict model, and fixed $K>0$,
\begin{equation}\label{eq:6}
 \E\big(I(KT)-KT/4\big)^2\le C_K n.
\end{equation}
\end{lemma}
\begin{proof}
The negative part follows as in~\eqref{eq:4}. To treat the positive part choose
three internal segments of length $\lfloor n/5\rfloor$ with distinct cuts and a
gap between each pair. On each take a stationary comparison with both forward
rates $p$, reverse rates zero, independently initialized and driven by that
segment's own arrows including the two cuts. Their internal currents $V_i$ are
independent. Each satisfies $\E(V_i-KT/4)_+\le C_K\sqrt n$ by~\eqref{eq:3} for its
mean and~\eqref{eq:4} for the negative part, with the time constant adjusted to
its length. At each chosen internal cut the target current is bounded above by
$V_i$ plus the initial height error from replacing the restricted initial sample.
Transporting to the target right end costs the change of the intervening mass.
Thus
\[
 I-KT/4\le \min_{1\le i\le3}(V_i-KT/4)_+ + E,\qquad \E E^2\le C_K n
\]
by taking the sum of absolute errors and using~\eqref{eq:3} at the two
deterministic times. No independence of $E$ is needed. The minimum divided by
$\sqrt n$ has tail at most $\min(1,C_K^3/x^3)$. Integration proves~\eqref{eq:6}.
\end{proof}

\subsection{Crossings and coalescence}\label{crossings}

Increasing the critical left birth rate by a fixed positive amount
gives a strict chain $H$ with the same right clocks. We couple
$H$ in stationarity above $S$.
Then $D=I_H(KT)-I_S(KT)$ is nonnegative and by~\eqref{eq:3} and~\eqref{eq:6}
\[
 \E D=(K/4+o(1))\sqrt n,\qquad \E D^2\le C_K n .
\]
The entrance threshold will depend on the crossing probability, so the latter
needs a lower bound uniform in $K$. For positive integer $K$ the $L^2$ triangle
inequality on the $K$ stationary increments gives $\E D^2\le C_1 K^2 n$.
Consequently $\Pr(D\ge K\sqrt n/10)\ge c>0$ with $c$ independent of $K$ for all
large $n$, by Cauchy-Schwarz.

At the end of entrance, sample $H$ conditionally on $S$ from this coupling. Start
another copy $H'$ of the strict model at $H\vee U$. Then $D_0\le U\le H'$ and
$I_{H'}-I_{D_0}\ge D$ in the fresh interval. The initial outer width
$m=|H'|-|D_0|$ is tight on scale $\sqrt n$ by entrance and~\eqref{eq:3}.
Thus we can now fix $K$ so that $\Pr(m>K\sqrt n/20)<c/2$.

For the three chains $D_0,U,H'$ new left ranks are marked zero, right clocks
coincide, and the final highest rank is $m-(I_{H'}-I_{D_0})$. On the good crossing
and width events it is at most $-K\sqrt n/20$. By~\eqref{eq:1} the probability of
survival together with this last rank bound is exponentially small in $\sqrt n$.
Thus in a fixed multiple of $T$ the two ordinary extremes coalesce with
probability bounded below. The same ordinary random update map acts on every word,
and independent repetitions give the claimed upper bound at every fixed tolerance.
This proves the upper bound of Theorem~\ref{rays}.

\section{Persistence on the critical rays}\label{persistence}

A short-time estimate proves the lower bound on the order of mixing.
To exclude cutoff we need a positive lower bound at \emph{every}
fixed multiple of $T$. Our test is a clipped count in the middle
third. The key point is that if its conditional expectation is still
nonconstant on the diffusive spatial scale at one time, a signed
pairing prevents that expectation from being constant at twice that time.

\subsection{A short-time mass test}\label{short}

We recall the short-time estimate of~\cite[Proposition~1, (60)]{interior}.
Starting both chains with the same independent fair bits, we compare
the target with the stationary half-density product chain obtained
by lowering the forward rates while keeping the reverse rates fixed.
On the common diagram the target currents dominate. At either cut
$i=\lfloor n/3\rfloor,\lfloor 2n/3\rfloor$ and $1\le t\le T/64$,
the expected difference is at most $Ct^{1/3}$. Indeed, on a segment
of length $m=\lceil t^{2/3}\rceil+2$ around the bond the fast
comparison of \secref{subdivision}, together with~\eqref{eq:3} and
contraction, costs $O(\sqrt m+t/m)$.

The stationary fair mass change of the middle interval has variance at most
$Ct^{2/3}$. Here are the details of the cut comparison used for this assertion.
The adjoint of a product chain interchanges bulk rates and replaces each boundary
birth/death pair $(s,d)$ by $(d u/(1-u),s(1-u)/u)$. It too preserves order. In a
stationary inner product between increasing functions with intervening semigroups,
inserting conditional expectation onto a set of bits can only decrease it. Move
preceding operators to the other side as adjoints and use the nonnegative
conditional covariance of increasing functions of independent omitted bits
(condition on one bit at a time). This argument permits repeated insertions.

At mesh $t/k$, projecting onto an interval after each step gives in the limit the
chain on that interval, since the projected one-step matrix is identity plus $t/k$
times the averaged generator plus $O(k^{-2})$. New cuts have left rates
$pu,q(1-u)$ and right rates $p(1-u),qu$, which preserve the product law. Thus a
cut increases the mass-change variance on the retained interval.

Cutting again retaining either one end increases that end's current variance, by
the negative off-diagonal covariance formula in \secref{current} and the same
comparison applied to the bit there. Retain $\lceil t^{2/3}\rceil$ sites and
use~\eqref{eq:2} at half density, then conservation. This proves the assertion.

Writing $M_B$ for middle-interval mass, the two nonnegative current errors now give
\begin{equation}\label{eq:7}
 \E_{\mathrm{fair}}|M_B(t)-M_B(0)|\le Ct^{1/3}.
\end{equation}
For each initial word test whether the mass lies within $h\sqrt n$ of its initial
value. Averaging over fair words, the invariant probability is at most
$C(h+n^{-1/2})$ by the fair binomial atom bound, regardless of the invariant law.
By~\eqref{eq:7} the probability of rejecting the initial count under
the evolved law, averaged over the same initial words, is at most
$Ct^{1/3}/(h\sqrt n)$. Taking $t=sT$ and $h=s^{1/6}$ gives
\[
 \liminf_{n\to\infty}d_n(sT)\ge 1-C s^{1/6}
\]
for small fixed $s>0$. This gives the lower bound at each fixed
tolerance in Theorem~\ref{rays}.

\subsection{A symmetric pairing and its limit}\label{pairing}

The preceding test detects memory at short times. To pass from $t$
to $2t$ we need to move the semigroup between the two arguments of
a pairing.
For this purpose we use Lazarescu's transfer matrix $U_0$ with
complemented columns~\cite[(28)--(32), (36)]{laz}. With the boundary
vectors and normalization of \secref{stationary}, the resulting
symmetric, possibly signed matrix is
\[
 X_{00}=e',\quad X_{11}=d,\quad X_{10}=X_{01}=1,\qquad
 \mathcal K_n(\eta,\xi)=w\prod_{i=1}^n X_{\eta_i\xi_i}z/Z_n.
\]
Indeed, in row and column order $0,1$ the local rows in $U_0$ are
$(1,e')$ and $(d,1)$, with $e'$ denoted by $e$ in~\cite{laz}.
At zero deformation $A_0=I$. Dividing our normalized rates by $p$
gives right rate one and $1-\theta=1/p$, so the boundary equations
reduce to ours and $Z_n=w(2+d+e')^nz$ is unchanged. Thus
$\mathcal K_n=U_0 C_{\mathrm{flip}}$, where $C_{\mathrm{flip}}$ complements
every column bit. Summing a local row or column gives $E$ or $D$,
so both marginals are stationary.

The commutation relation in~\cite[Appendix~B]{laz} concerns a product
of transfer matrices. We need a transpose identity for the single
matrix with complemented columns. For $L$ acting on column functions,
\begin{equation}\label{eq:8}
 L^\mathsf T\mathcal K_n=\mathcal K_n L.
\end{equation}
For a direct check put
\[
 \widehat X_{10}=-1,\qquad\widehat X_{01}=1,\qquad
 \widehat X_{00}=\widehat X_{11}=0.
\]
The difference between the two incoming-minus-outgoing bulk actions on successive
letters $u,v'$ equals $\widehat X_u X_{v'}-X_u\widehat X_{v'}$. For two diagonal
letters the difference is zero. With exactly one off-diagonal letter this uses
$p-q=1$, and for $10,01$ it is $q e'd-pde'-(p-q)=-2$, with the opposite sign in
reverse order and zero for equal letters. At letter $10$ the left difference
evaluates to $\alpha(1+e')-\gamma(1+d)$ and the right to
$\delta(1+e')-\beta(1+d)$, with opposite signs at $01$ and zero for diagonal
letters. This cancels the telescope.

For $a=1>b$ read both words \emph{from the right}, using spins $1-2\eta_i$ and
interpolating their partial sums divided by $\sqrt n$ on $[0,1]$. Call the paths
$X,Y$ in this section. Then as finite signed measures of bounded total variation,
\begin{equation}\label{eq:9}
 \mathcal K_n\ \Longrightarrow\ \mathcal K=\mathcal L\big((R+W)/\sqrt2,(R-W)/\sqrt2\big),
\end{equation}
where $R$ is a standard Brownian meander of length 1 (Brownian motion started at
$x>0$, conditioned to remain positive, in the limit $x\downarrow0$), and $W$ is
independent standard Brownian motion. The absolute measures are tight.
For one path the finite-dimensional meander limit follows from
Bryc and Wang~\cite[Theorem~1.3]{bw} after reversing the segment and
counting holes. Schmid and Yang~\cite[Theorem~1.5]{fan} approximate
stationary restrictions by discrete excursion or meander laws.
Doubling requires the joint limit in~\eqref{eq:9} together with
tightness for the absolute measures, since the tests will vary with $n$.

Two-layer representations of the stationary measure are available
under Liggett's condition in Bryc~\cite[Theorem~1.1]{bryc} and for
general fan parameters in Hegde and Yang~\cite[Theorem~2.5]{hy}.
Here the particular pairing is dictated by~\eqref{eq:8}.

We detail this limit to address signed endpoints. In the lazy walk representation
of \secref{stationary} the two spin sums are the reversed index displacement plus
and minus the same flat-step sign sum. Each move across the edge $(k-1,k)$ has
extra weight $\sqrt{1-\theta^k}$. First take the ordinary killed walk started at a
fixed $i$, conditioned on survival through $n$. Its height divided by $\sqrt{n/2}$
converges to $R$. Indeed the reflected binomial formula in \secref{stationary} and
Stirling's formula give the positive killed Gaussian transition density
\[
 p_t^+(x,y)=\varphi_t(y-x)-\varphi_t(y+x),\qquad
 g_t(x)=\int_0^\infty p_t^+(x,y)\,dy=2\Phi(x/\sqrt t)-1
\]
in scaled coordinates, where $\varphi_t$ is the centered normal density of
variance $t$. For the first step to positive time $s$, the difference of the two
binomial terms divided by survival to $n$ gives the entrance density proportional
to $y s^{-3/2}\exp(-y^2/(2s))$, multiplied by $g_{1-s}(y)$ for the remaining
survival. To see the normalization directly, survival is the sum of $2i+2$ central
terms of $f_n$, asymptotic to $2(i+1)/\sqrt{\pi n}$. Telescope the consecutive
differences in \secref{stationary} for the first transition. Subsequent
transitions use $p_t^+$ and the terminal survival factor, giving exactly the limit
of the Brownian conditioning above. The local limits are uniform on compact
positive height intervals. Near zero the killed bound controls the mass, and the
maximum bound in \secref{stationary} controls large heights.

For tightness up to time $\epsilon n$, the remaining survival bound and the
harmonic change of measure in \secref{stationary} give a conditional probability
at most $C_i(\epsilon+n^{-1})/h^2$ to exceed $h\sqrt n$. After $\epsilon n$ the
law of future increments is bounded by $C_i/\sqrt\epsilon$ times the free
increment law, by dropping future killing. The fourth moment bound $C m^2$ for $m$
free steps gives tightness there. The flat-step clock divided by $n$ converges
uniformly to half elapsed scaled time, by exponential binomial bounds even after
dividing by survival. Conditional on that clock the sign walk is independent, and
the elementary random walk invariance principle gives the independent second
coordinate.

One may first truncate the right starting weight to bounded $i$, since the
absolute error after normalization is bounded by $C\sum_{i>A}(i+1)|z_i|$. Replace
the final left weight by its positive limit, with vanishing normalized error by
the killed bound and exponential decay of the difference. Dropping move factors
after step $m$ costs at most
\[
 C_i\sqrt n\sum_{k=m}^{n-1}(k+1)^{-3/2}(n-k)^{-1/2}
 \le C_i(m+1)^{-1/2}
\]
after normalization. Indeed bound one lost factor by $C\theta^{X_k}$, use the
killed kernel up to $k$ and survival thereafter, and sum the resulting polynomial
times geometric series in the height. For fixed $m$ condition on the finite
initial path. All surviving continuations have the same scaled limit. Thus for any
bounded continuous test the integral minus its limiting expectation times the
total mass tends to zero by the truncations, and the mass is 1 by construction.
This also proves the assertion about absolute tightness.

\subsection{Strict covariance for the limiting pairing}\label{sign}

We need strict negativity because equality at one doubling time
would otherwise be compatible with a nonconstant test at the preceding
time.

\begin{lemma}\label{covlemma}
Let $(X,Y)$ have the limiting law in~\eqref{eq:9}. On continuous paths beginning
at zero, order paths by \emph{increments}, so $x\preceq y$ if $y-x$ is
nondecreasing. If $F$ is bounded, Lipschitz in uniform norm, increasing for this
order and nonconstant, then
\begin{equation}\label{eq:10}
 \Cov_{\mathcal K}(F(X),F(Y))<0.
\end{equation}
\end{lemma}

\begin{proof}
We first prove nonpositive covariance. If equality held, observing a
small noisy part of one path would impose a sign constraint on the
linear responses of the two tests. A perturbation at the observation
time will contradict that constraint.

\paragraph{Nonpositive covariance under conditioning.} First consider independent
Bernoulli variables in a list conditioned by lower bounds on specified partial
sums. Increasing functions of disjoint groups have nonpositive covariance. We
include the argument. All statements allow fixed bits by deleting them and
adjusting the bounds. Forward masses at a given partial sum are log concave with
interval support, since convolution with a Bernoulli law and truncation below
preserve this property. The same holds for the backward probabilities of
satisfying future constraints as a function of the current sum, by the same
recursion. For convolution this follows by expanding the log concavity inequality
and using the monotone ratios of adjacent terms.

Given the terminal sum, the bits are stochastically increasing in that sum. To see
this, draw the last bit backwards. The odds for a one are its original odds times
the ratio of the preceding masses at $k-1,k$ given sum $k$, increasing
in $k$. Common uniforms preserve the order of both the chosen bit and
the remaining sum at each step. The
analogous forward drawing of future bits given a starting height uses odds
proportional to the backward probability ratio at $k+1,k$, decreasing in $k$. The
future bits are therefore stochastically decreasing in the starting height, while
the running heights remain ordered. Zero probabilities at endpoints give forced
choices.

Conditioning one bit to 1 instead of 0 decreases the other bits in stochastic
order. Indeed the preceding sum has masses proportional to $f(k)g(k+b)$ for bit
$b$, with $f$ the preceding masses and $g$ the remaining probabilities including
any constraint at this bit. By the two log concavities the preceding sum decreases
and the sum just after increases in stochastic order. Under the common
quantile coupling the preceding sum thus falls by zero or one.
The backward and forward drawings give the desired order on both
sides. This proves the assertion when one group is a singleton.

The last step is the Feder--Mihail induction described by
Pemantle~\cite[Section~1.5]{pem}. For general disjoint groups and an
increasing function $U$ on the first,
$\Cov(U,\sum_i X_i)\ge0$ by the terminal-sum observation. Every bit outside its
group has nonpositive covariance with $U$, so some bit inside has nonnegative
covariance. Condition on it, apply induction on the number of bits to conditional
covariances, and use the opposite signs of the two covariances with that bit for
the conditional means. This proves the assertion.

We pass to two independent Gaussian paths with independent increments
of arbitrary positive variances and deterministic continuous shifts.
For \emph{bounded continuous} tests increasing in the increment order,
one on each path, the same inequality holds under lower barriers on
the sum at finitely many positive times. Indeed, on a finite grid
approximate each increment by a deterministic shift plus a block of
fair signs of common small size, varying the block lengths to match
the variances in the limit. In chronological order each pair of
blocks ends at a possible barrier, with the shifts absorbed into
its level. Gaussian ties have probability zero. Polygonal
interpolation preserves the order. At positive starting height we
can therefore refine the grids and impose survival on a dense set
of times, provided survival has positive probability. Finally the
entrance limit gives nonpositive covariance for~\eqref{eq:9}.

\paragraph{A test by noisy observation.}
On an interval $D\subset(0,1)$ with $\inf D>0$, observe the increments
of $\lambda X+\sqrt{1-\lambda^2}\,Z$, where $0<\lambda<1$ and $Z$ is
a fresh Brownian motion. We claim that the covariance of $F(X),F(Y)$
conditional on this observation is still nonpositive.

Start under the free law of two independent Brownian paths $X,Y$,
with survival imposed later on $x+(X+Y)/\sqrt2$ for $x>0$. Gaussian
regression under the free law leaves independent increments, with
a deterministic shift for $X$ given the observation and variance rate
$1-\lambda^2$ on $D$. The law of $Y$ is unchanged. Weighting this
conditional law by survival gives the conditional law in the survival
experiment. The preceding inequality applies for almost every
observation under that law.

To pass this conditional assertion to the entrance limit, split at
a fixed $s$ strictly between zero and $\inf D$. We prove convergence
in signed total variation on the two paths of increments after $s$,
with any bounded continuous weight on the full paths. Under survival
the summed coordinate at $s$ has density $p_s^+(x,h)g_{1-s}(h)/g_1(x)$,
converging in $L^1$ by pointwise convergence to a probability density.
Given $h$, the future is the same conditioned Brownian motion for
every $x$ and for the entrance law.

The initial bridge converges weakly to the entrance bridge. For instance it is the
radius of a three-dimensional Brownian bridge from a vector of length $x$ to a
random point of radius $h$ with angular density proportional to the free Gaussian
transition density. Integrating in polar coordinates gives radial transition
$(h/x)p_s^+(x,h)$, whose factors telescope under bridging. The bridge
representation gives convergence by continuity.

The independent difference motion can be kept fixed. With the
vanishing initial offset removed, integrate each bounded weight over
the past bridge given $h$, the future and the difference motion.
Dominated convergence and the $L^1$ limit of the height densities
give the asserted signed total variation convergence. The same
observation kernel acts on the tail increments for every starting
height. Consequently the four observation densities weighted by
$1,F(X),F(Y),F(X)F(Y)$ converge in $L^1$ relative to the free
observation law. Along one subsequence all four converge almost
everywhere. The product of the first and fourth is bounded above
by the product of the middle two, so the conditional inequality
passes to the limit wherever the first density is positive.

For bounded $U$ define $c_{U,X}(s)$ by
\[
 \Cov\left(U,\int_D h\,dX\right)=\int_D h(s)c_{U,X}(s)\,ds
\]
for deterministic square integrable $h$, and similarly for $Y$. These densities
exist in $L^2(D)$, since relative to free Brownian increments after $\inf D$ the
joint increment law has bounded density (drop future survival after that time and
use $g_s(x)/g_1(x)$ at $x\downarrow0$). If equality held in~\eqref{eq:10}, then
with $U=F(X),V=F(Y)$ one would have
\begin{equation}\label{eq:11}
 \int_D c_{U,X}(s)c_{V,X}(s)\,ds\ge0 \quad\text{for every such }D.
\end{equation}
Indeed the law of total covariance makes the covariance of the
conditional means nonnegative in the equality case. Let $G$ be the
free Gaussian law of the increments on $D$ and $f_0,f_U,f_V$ the
densities relative to $G$ of the $X$ increments weighted by $1$,
$U-\E U$, $V-\E V$, respectively. These densities are bounded.
Writing $T_\lambda$ for Gaussian averaging with correlation $\lambda$,
we can express the covariance of the conditional means as
$\int (T_\lambda f_U)(T_\lambda f_V)/(T_\lambda f_0)\,dG$, with the
integrand set to zero on a zero denominator. On products of
normalized Hermite polynomials of coordinates in an
orthonormal basis of $L^2(D)$ the operator multiplies degree $k$ by $\lambda^k$, by the
exponential generating function. These products are complete by finite-dimensional
Gaussian polynomial density and increasing finite-coordinate conditioning.

Thus $T_\lambda f_U/\lambda$ and $T_\lambda f_V/\lambda$ converge
in $L^2(G)$ to the first-degree projections of $f_U,f_V$, with coefficients
$c_{U,X},c_{V,X}$. Also $(T_\lambda f_0-1)/\lambda$ converges in
$L^2(G)$, so uniform integrability of its square gives
$G(T_\lambda f_0<1/2)=o(\lambda^2)$. There the original integrand is
bounded in absolute value by a constant times $T_\lambda f_0$, by
boundedness of the conditional means. Elsewhere the inverse denominator
is bounded and tends to one in probability. Dividing the integral by
$\lambda^2$ and using $L^1$ convergence of the scaled numerator
proves~\eqref{eq:11}.

\paragraph{Strict sign of the cross response.} We next show $c_{U,Y}(s)<0$ almost
everywhere in $(0,1)$. A perturbation of the unconditioned $Y$ at a single time
changes the future survival probability. Conditional on survival this changes the
distribution of the height at the split, and hence the increments of $X$ on both
sides of it. We give details of the directional calculation because ordinary
negative association alone does not imply~\eqref{eq:10}.

At a split $s\in(0,1)$ write $f(x)=x\exp(-x^2/(2s))$ and $g(x)=g_{1-s}(x)$ on
$x>0$. The split height has density proportional to $f(x)g(x)$. Insert a
deterministic upward step $h$ at the split in the underlying summed Brownian
motion and cancel it in the observed path by an opposite step of the difference
motion. In normalized $R,W$ coordinates this amounts to the following
construction. A common uniform quantile gives the pre-step height
$x_h$ with density proportional to $f(x)g(x+h)$, with $g=0$ at
nonpositive arguments. Given $x_h$, the past is the entrance bridge
to $x_h$ and the future is surviving Brownian motion from $x_h+h$.
Subtracting $h$ from the entire future gives a continuous path
$R_h^0$. Put $X_h=(R_h^0+W)/\sqrt2$, so $X_0=X$. At $h=0$,
\[
 -1<\dot x_0<0 .
\]
Indeed the derivative of the log density up to a constant is $g'/g$, strictly
decreasing. The density of the post-step height uses $f(x-h)g(x)$, with derivative
of log density $-f'/f$, strictly increasing. Differentiating each distribution
function at any interior quantile proves the two strict inequalities. The same
likelihood ratio argument gives $-h\le x_h-x_0\le0$ for $h>0$.

The past, read backwards, can be coupled for all these heights by the same
Brownian noise with drift $1/z-z/(s-t)$ at reversed time $t$. This is the radial
bridge to zero, by the three-dimensional representation and It\^o's formula. The
future uses common Brownian noise with drift $\partial_z\log g_{1-t}(z)$ at time
$t$. This follows by conditioning the killed transition with the remaining
survival factor, or by differentiating the heat equation for that factor.

Both diffusions stay positive on compact intervals away from the pinned endpoint,
by the bridge or survival descriptions. The locally smooth equations have unique
solutions up to leaving such intervals, so the synchronous couplings are valid by
localization. Both drifts are strictly decreasing in $z$. Under common noise the
difference of two ordered solutions stays ordered and decreases in magnitude, by
the scalar difference equation. The derivative in initial height is the
exponential of the integral of the spatial drift derivative, strictly positive and
strictly decreasing on interior time intervals.

Consequently $X_h-X_0$ has nonpositive increments for $h>0$, has sup norm at most
$h/\sqrt2$, and its first variation has strictly negative slope on every compact
subinterval of either open half. These statements use reversal on the past, and
subtraction of the constant step on the future. Explicitly, with $D_-(v)$ and
$D_+(v)$ the two derivatives in initial height at elapsed times $v$ in these
coupled diffusions, the variation of $X_h(t)$ at zero is
\[
 \frac{1}{\sqrt2}
 \begin{cases}
   \dot x_0 D_-(s-t),&t<s,\\
   \dot x_0,&t=s,\\
   (1+\dot x_0)D_+(t-s)-1,&t>s .
 \end{cases}
\]
In particular on any fixed nondegenerate closed interval $E$ strictly inside
either half the negative slope of the first variation is bounded below in
magnitude by a random $b_E>0$ depending only on the meander coupling.

For a smooth bounded increasing cylinder $F_m$ depending on path values at a
finite grid and Lipschitz with common bound $L_0$, one has for almost every $s$
\begin{equation}\label{eq:12}
 c_{F_m(X),Y}(s)=\frac1{\sqrt2}\left.\frac{d}{dh}\E F_m(X_h)\right|_{h=0}.
\end{equation}
Here is a verification of the step differentiation. The $W$ term in $Y$ gives
minus the derivative for a step in $W$ by Gaussian integration by parts. For the
$R$ term, take an increment from $s$ to $s+\Delta$ avoiding grid points. In the
unnormalized killed density integrate the factor
$(z-x)p_\Delta^+(x,z)/\Delta$ against the preceding entrance density with grid
observations and the remaining transition integral from $z$. In the limit this
differentiates the latter integral in its initial height at $x$. Indeed the free
Gaussian term integrates by parts in $z$, with zero boundary term since the
remaining killed integral vanishes at zero. The image term tends to zero because
the preceding density is $O(x)$ at zero and the remaining integral is $O(z)$, so
the contribution with $(x+z)\varphi_\Delta(x+z)/\Delta$ is $O(\Delta)$. The
Gaussian tails and a fixed positive gap to the next grid time bound the
derivatives integrably.

For clarity, let $N_{F_m}(h)$ be the unnormalized survival integral
with the future started $h$ higher and the cancelling step $-h$ in
$W$. Write $Z(h)=N_1(h)$ for the same integral with the constant
test. Then $\E F_m(X_h)=N_{F_m}(h)/Z(h)$. Subtracting the constant-test
contribution in the covariance gives
$c_{F_m(X),Y}(s)=[N'_{F_m}(0)-\E[F_m(X)]Z'(0)]/[\sqrt2\,Z(0)]$.
The factor $1/\sqrt2$ comes from $Y=(R-W)/\sqrt2$. This proves
\eqref{eq:12} between grid points, where we take its right side as
the representative of the density. The uniform difference bound
allows differentiation inside the synchronous expectation.

Interpolate on a sequence of grids of vanishing mesh and smooth
the values at the positive grid times by independent shifts with
smooth densities and supports shrinking to zero. These cylinders
$F_m$ preserve increment monotonicity and the common Lipschitz bound.
Intersect the full-measure sets in~\eqref{eq:12} for all $m$ and
remove all grid points. For a split $s$ in this set, consider closed
intervals $E$ with rational endpoints strictly inside either half.
Writing $e_E(t)=\int_0^t\mathbf1_E(u)\,du$, the first variation bound
and monotonicity give
$\left.\frac{d}{dh}\E F_m(X_h)\right|_{h=0}
 \le-\E[(b_E\wedge1)\partial_{e_E}F_m(X)]$.
The directional derivatives are nonnegative and uniformly bounded.

Conditional on the meander coupling, Gaussian integration by parts
in $W$ gives convergence of $\E_W[\partial_{e_E}F_m(X)]$ to the
derivative of $\E_W F((R+W)/\sqrt2+\tau e_E)$ at $\tau=0$.
That derivative is nonnegative, and is
strictly positive if $F$ changes along this direction anywhere. Indeed condition
on the Gaussian component orthogonal to the direction, then use strict positive
covariance of a nonconstant increasing function of one normal variable with that
variable. Continuity and full support of $W$ give a positive probability of a
change. This reasoning applies to any interior interval in either half, using the
future drift when needed.

For each such $s$ at least one of these directions changes $F$.
Otherwise $F$ would be invariant under their span, which is dense
in uniform norm. Indeed, in a polygonal approximation we may erase
the slope on arbitrarily short intervals about $0,s,1$ and approximate
the remaining breakpoints by rationals. Consequently the chosen
representatives in~\eqref{eq:12} have strictly negative limsup on
the common full-measure set.

On each $[1/j,1-1/j]$, $j\ge3$, bounded convergence of the weights
and the bounded tail density give $L^2$ convergence of the covariance
densities by orthogonal projection. A diagonal subsequence converges
almost everywhere on all these intervals to $c_{U,Y}$. The negative
limsup therefore gives $c_{U,Y}<0$ almost everywhere on $(0,1)$.

\paragraph{Excluding equality.}
Since the two tests use the same $F$, exchange symmetry gives
$c_{V,X}=c_{U,Y}<0$ almost everywhere. Also $c_{U,X}-c_{U,Y}$ is the response of
the independent Gaussian difference path, nonnegative by integration by parts and
monotonicity. We need that $c_{U,X}$ is positive on a set of positive measure. In
fact $\Cov(U,R(1))\ge0$ since the entrance bridge to a higher endpoint has larger
increments under the reversed coupling above. Also $\Cov(U,W(1))>0$ by the same
Gaussian direction argument with direction $t\mapsto t$. If $F$ were invariant
under this direction, it would be constant on polygonal paths by sandwiching their
increments between those of two straight lines, hence constant everywhere. Thus
$\Cov(U,X(1))>0$. Since $X(s)\to0$ in $L^2$ as $s\downarrow0$ by the entrance
density, the desired positive set exists. This contradicts~\eqref{eq:11} by
interval differentiation. This proves~\eqref{eq:10}.
\end{proof}

\subsection{Doubling the observation time}\label{doubling}

The doubling argument in~\cite[(57)]{interior} uses a spin
correlation inequality. Here its role is played by the strict
path inequality~\eqref{eq:10}. For the middle third $B$ from
\secref{short} set
\[
 F_n(\eta)=\max\left\{-1,\min\left\{1,
   n^{-1/2}\sum_{i\in B}(1-2\eta_i)\right\}\right\}.
\]
It is increasing in the reversed hole bits. For every $t$, $P_t F_n$ is bounded by
1, increasing, and uniformly Lipschitz on the lattice path set in uniform norm.
The Lipschitz estimate follows by rebasing heights at the right, using
contraction, then taking the difference at two cuts. The constant does not depend
on time.

Along any subsequence we can extract locally uniform limits on compact path sets
by Lipschitz extension and a diagonal argument on a countable dense set. Limits
are increasing in increments. To see this, approximate two ordered polygonal paths
by ordered spin words, rounding the cumulative number of positive spins for the
lower path and adding the required extra positive spins on each linear piece among
its negative spins, spaced to within bounded cumulative rounding error. For fixed
slopes the lower path has negative spins at intervals of bounded length by
cumulative rounding. The rounding errors divided by $\sqrt n$ vanish. General
ordered paths follow by interpolation.

The pairing need not be a positive joint probability at finite $n$. Covariance
here denotes its bilinear integral minus the product of the two marginal means.
Put $C_n(t)=\Cov_{\mathcal K_n}(F_n(X),(P_tF_n)(Y))$, using the signed pairing.
By~\eqref{eq:8},
\[
 C_n(2t)=\Cov_{\mathcal K_n}((P_t F_n)(X),(P_t F_n)(Y)).
\]
For every sufficiently small fixed $s>0$, every subsequential path limit of
$P_{sT}F_n$ is nonconstant. Indeed by~\eqref{eq:7} its mean absolute difference
from $F_n$ under the fair law is at most $Cs^{1/3}$. The fair paths converge to
Brownian motion by the independent-sign invariance principle, and the clipped
middle increment of that motion has positive mean absolute distance from the best
constant. This proves nonconstancy uniformly for small $s$.

Now fix any $s>0$ and halve it finitely many times to enter that range. If a limit
of $P_{sT}F_n$ were constant, extract limits along the same subsequence at all
these times.

At the first doubling from a nonconstant limit to a constant limit, the left side
of the covariance identity tends to zero and the right side is strictly negative
by~\eqref{eq:9} and~\eqref{eq:10}. Absolute tightness justifies passage with the
varying tests. This is impossible.

If $d_n(sT)$ had a subsequence tending to zero, $P_{sT}F_n$ would be uniformly
within $2d_n(sT)$ of its invariant mean, again impossible. Thus $\liminf_n
d_n(sT)>0$ at every finite $s>0$. With the upper bound $t_{\mix}(1/4)\le CT$,
choose a fixed tolerance smaller than $1/4$ and the positive liminf at $2C$. For
this tolerance $\varepsilon$, eventually $t_{\mix}^{(n)}(\varepsilon)>2CT$ whereas
$t_{\mix}^{(n)}(1-\varepsilon)\le CT$. This proves the no-cutoff assertion, with
reflection giving the other ray.

\section{The coexistence curve from arbitrary starts}\label{coexistence}

On $a=b>1$ put $r=\ell\in(0,1/2)$, $b_*=1-r$, $w=b_*-r$ and
$D_*=j(r)w$. The two equilibrium densities now differ by $w$, so an
interface traversing the segment changes the mass by order $n$.
The currents at the ends have equal means. Their fluctuations on the
$n^2$ time scale drive the mass across this interval.

We couple the target $X=X^{r,b_*}$ with $L=X^{r,r}$, $H=X^{b_*,b_*}$
and $Z=X^{1/2,1/2}$. The three product chains start by thresholding
the same independent site uniforms and use nested clock streams.
We first recover the driving motion of Shmalo~\cite[Proposition~5.1]{shmalo}.
The issue for arbitrary starts is that two targets of the same mass
can place their particles at entirely different discrepancy ranks.

\subsection{Localization and fluctuations of product currents}\label{noise}

We recall the product-current bounds of Shmalo~\cite[Lemma~2.1]{shmalo}.
For a stationary product chain at fixed density $u$, either current
centered by $tj(u)$ satisfies
\begin{equation}\label{eq:13}
 \E e^{h(J-tj(u))}\le e^{Ch^2 t}\quad(|h|\le1),\qquad
 \E |J-tj(u)|^4\le C t^2\quad(t\ge1).
\end{equation}
For the input use product reversal as in \secref{short}. Conditional on the
terminal bit being one rather than zero, the input is stochastically larger since
it is minus the reversed input and the two reversed chains share the same other
initial bits and arrows. Thus the centered bit paired with the exponential has the
sign of $h$. Its coefficient in differentiating the exponential moment is
$\gamma(e^{-h}-1)-A(u)(e^h-1)$, of opposite sign.

The remaining coefficient after centering is $A(u)(1-u)(e^h-1-h)+\gamma
u(e^{-h}-1+h)\le Ch^2$. Integrate, and use $h=\pm1/\sqrt t$ to get the fourth
moment. Reflection gives the output result.

\paragraph{Effect of a remote discrepancy.}
For the localization in~\cite[Lemma~4.1]{shmalo} we keep track of
the distance to the boundary, so that the errors can be summed over
sites. For $u<1/2$ write $p_i(t)$ for the probability of deletion on the left by $t$ of a
discrepancy at $i$ with product background. For $t\le T_0 n^k$ with any fixed
$k,T_0$,
\begin{equation}\label{eq:14}
 p_i(t)\le C e^{-c i}\quad (i\ge1),
\end{equation}
where constants can depend on fixed rates. Enlarging $C$ handles bounded $i$.
Compare to a stationary $X^{u',u'}$ with $u<u'<1/2$, starting by common site
uniforms conditional on an outer disagreement at $i$. This costs a fixed factor
$1/(u'-u)$. The middle chain uses the lower rates and has one mark at $i$
initially. Its rank is $1+\operatorname{Bin}(i-1,u'-u)$, exceeding $2m$ except
with exponentially small probability in $i$, for $m=\lfloor (u'-u)i/8\rfloor$. New
ranks carry zeros and extra lower right deaths can reset the mark. The left rank
endpoint satisfies
\[
 e(s)\le m-c_0 s\quad(s\ge0)
\]
except on an event of probability $Ce^{-c i}$, with $0<c_0<(j(u')-j(u))/2$.
Apply~\eqref{eq:13} and Cauchy-Schwarz at integer times with a small fixed
exponential parameter, then the Poisson bound on the boundary attempts in each
unit interval and sum the exponential tails. For deletion in $[d,d+1]$ the one
must be at rank at most $m+1-c_0d$ just before a left clock. Apply~\eqref{eq:1}
conditionally at the left boundary clocks, whose expected number per unit interval
is bounded, and sum in $d$. This proves~\eqref{eq:14} even for unlimited time.

For a stationary low-density product chain one may independently replace all
initial bits and driving randomness in the right half, including the midpoint
bond, with exponentially small probability of changing the input path on any fixed
polynomial horizon. For bits, replace one at a time and use~\eqref{eq:14}.

For clocks divide time into cells of size $\Delta$, replacing one cell at a time.
The state before each comparison is product, independent of that cell. At fixed
$n$ the probability summed over cells of two or more rings counting both clock streams
tends to zero as $\Delta\downarrow0$. A single altered right ring changes at most
one bit or a swap, the latter compared by two bit flips through $00$. The extra
conditioning on the neighboring bit costs at most $1/\min(u,1-u)$. Later common
clocks give~\eqref{eq:14} for the probability of changing the left current. The
polynomial expected number of rings is absorbed in the exponential. The analogous
assertion for a high-density product output follows by reflection.

\paragraph{\texorpdfstring{V\kern0.04em a}{Va}riance and coalescence at low density.}
Shmalo~\cite[Proposition~4.2]{shmalo} gives the low-density variance
with an $O(n)$ remainder. We obtain the coefficient from \secref{current}
and bound the remainder by a lifetime in the reversed process.
Differentiating the stationary current along the product curve gives
\[
 j'(u)=(1-u)A'(u)H_L+u B'(u)H_R ,
\]
since the partial derivatives of flux are $(1-u)H_L$ and $uH_R$ by insertion at
the opposite end. As $(1-u)A'(u)=\hat c_L$ and $H_R\le Ce^{-cn}$ by~\eqref{eq:14},
$\sigma^2=j(u)j'(u)+O(e^{-cn})$. At finite time for the input the covariance
density of \secref{current} gives
\[
 \Var J(t)=t\sigma^2+2j(u)\hat c_L\int_0^t(p_1(\infty)-p_1(s))\,ds .
\]
The integral is at most the mean lifetime of the discrepancy from
site 1. For the reversed chain, define $P^*_{ij}$ by the analogous
single-discrepancy experiment. The covariance representation in
\secref{current} gives $P_{1i}(s)=P^*_{i1}(s)$. In the reversed chain
the left deletion rate at site 1 is $\hat c_L$. Consequently
\[
 \hat c_L\int_0^\infty \sum_{i=1}^n P_{1i}(s)\,ds
 =\sum_{i=1}^n\Pr_i^*(\text{deletion on the left})\le n.
\] Thus at
diffusive times the remainder is $O(n)$. In particular $H_L\ge c>0$ for a
low-density product family at fixed $u$, uniformly in $n$, also directly from the
differentiated identity.

In physical units the coefficient $vj(u)(1-2u)$ also follows by
differentiating the low-density current cumulant formula of Gorissen,
Lazarescu, Mallick and Vanderzande~\cite[(23)]{glmv} twice at zero.
The finite-time remainder above will matter when we change time scales.

We also need linear-time coalescence~\cite[Lemma~5.2]{shmalo}.
In a low-density product model the common arrows couple all initial
words by time $Cn$ with failure probability $O(e^{-cn})$. The empty
and full copies serve as lower and middle chains and a full copy at
$u'\in(u,1/2)$ as upper chain. New ranks carry zeros and resets
are to zero. At time $Cn$ the two outer input currents differ by
at least $2n$ in favor of the upper with
exponentially high probability by~\eqref{eq:13}, paying at most $n$ for each
arbitrary start by height contraction. Then $f\le-n$ and~\eqref{eq:1} removes all
marks with exponentially high probability. The statement applies in reflection to
high-density products.

We can now identify the driving noise. In normalized diffusive time put
\[
 B_n(t)=\big(J_L(n^2t)-J_H(n^2t)\big)/n.
\]
It converges on bounded time intervals to Brownian motion of variance rate $2D_*$.
Indeed each centered product input or output divided by $n$ is tight with
continuous limits by~\eqref{eq:13} applied to stationary increments. Interpolate
at integer original times, using the fourth moment bound for the continuity
criterion (inside one mesh interval use linearity), and bound the interpolation
error by Poisson tails.

For each deterministic finite partition one may restart a copy from an independent
stationary product state on each interval. Each scaled increment error is
$O_{L^2}(n^{-1/2})$ by height contraction and the maximal inequality for
independent centered partial sums at the restart. Thus limit increments are
independent. The variance just proved and the fourth moment bound give the
Brownian variance and Gaussian law, for example by subdividing each increment into
$m$ equal independent increments and applying the fourth moment central limit
criterion as $m\to\infty$.

Product masses divided by $n$ converge uniformly to their densities, by binomial
tails at the integer times and Poisson bounds between. Therefore replace $J_H$ by
$I_H$ at cost $o_{\Pr}(n)$ before scaling. Independently resample the far halves
in the two product chains as above. The resulting two paths are independent and
unchanged with probability tending to one, which proves the joint assertion. These
arguments apply to any fixed $T_0$.

\subsection{Erasing an arbitrary arrangement of marks}\label{marks}

For sorted marks the moving threshold below is the one in
Shmalo~\cite[Lemma~3.2]{shmalo}. When $L\le X\le H$, the left boundary
appends zeros and the right appends ones, with other effective changes
deleting ranks. Extend the
marks by zeros on $i\le e$ and ones on $i>f$. Thus for $e\le i\le f$,
$S_i$ counts only the marks of value one at ranks strictly greater
than $e$ and at most $i$. Put
\[
 S_i=\#\{\text{ones in }(e,i]\},\qquad
 K=f-S_f,\qquad |X|=|H|+e-K.
\]
With the extension $S_i=0$ for $i\le e$ and $S_i=S_f+i-f$ for $i>f$,
$K-e$ is the number of zeros in the list.
A left deletion of a one raises $K$ by one, a right deletion of a zero lowers it
by one, and no other event changes it. We call these two kinds of changes
exceptional deletions, irrespective of where $K$ lies. Write
\[
 V_i=\theta^{i-K}(\theta^{-S_i}-1).
\]
At an interior sort its conditional mean is updated by the rule $(\theta
V_{i-1}+V_{i+1})/(1+\theta)$ as in~\eqref{eq:1}. On surviving interior indices, a
left exceptional deletion raises $K$ and lowers $S_i$, preserving the first term
and increasing the subtracted term. A right exceptional deletion multiplies $V_i$
by $\theta$. Other boundary changes leave the extended counts there unchanged. On
or outside the endpoints $V_i$ is zero or $1-\theta^{i-K}\le1$. Hence starting
with zeros followed by ones gives $\E(V_i\mid\text{schedule})\le1$ throughout.

\paragraph{Control from arbitrary marks.}
An arbitrary initial word may give an unsorted list with $V_i$ exponentially
large. We need a uniform bound after a time of order $n$. Here is a comparison
which also gives exact coupling at equal mass. Include the stationary product $Z$
above between $L,H$ on the same diagram. At a deterministic restart when ordered,
number ranks anew and count currents from that time. The choice of a restart on a
successful ordering event is made using only past information. Define
\[
 T_i^Z=S_i^Z-(J_Z-J_L)
\]
where $S_i^Z$ counts the $Z$ marks from the left. At boundary operations $T_i^Z$
on surviving interior indices is unchanged because left changes of the count are
exactly the relative input, and right changes do not affect that prefix. This
statement includes resets of an endpoint mark by a clock acting on $Z$ and only
one of the outer chains.

For a fixed outer schedule let $u_i$ solve the $V$ averaging rule with initial
value one at strict interior indices and zero boundary, keeping surviving values
and assigning zero at endpoints and newly interior old endpoints. Then
\begin{equation}\label{eq:15}
 \E(V_i\mid\text{schedule})\le1+\theta^{-2n}u_i .
\end{equation}
This holds initially and follows at each step by the averaging and
boundary inequalities. To represent $u_i$, trace an index backwards
using new independent coins, separate from the hidden sort directions.
At a sort at its index the path jumps left with probability
$\theta/(1+\theta)$ and right otherwise. It dies if it reaches an
endpoint or crosses back to an old endpoint. Thus $u_i$ is the
probability of survival to restart. We will need the same estimate
with the bias reversed.

Fix a large constant $A_1$. At time $C_2 n$ after restart, except with probability
$C e^{-cn}$,
\begin{equation}\label{eq:16}
 J_Z-J_L\ge (A_1+2)n,\qquad |e|\le n .
\end{equation}
This follows from~\eqref{eq:13} by choosing $C_2$ large enough, since
$j(1/2)>j(r)=j(b_*)$. On this event \emph{every} surviving backward path makes at
least $A_1 n$ jumps. In fact $T_i^Z$ is at most $-(A_1+1)n$ at the terminal time
and nonnegative at restart. Following any surviving path backwards leaves it
unchanged at boundary updates and sorts elsewhere. At a jump the difference
between the previous neighbor's count and the new count here has absolute value at
most one, since both are between the two old neighboring counts with the same two
bits in total. Thus the total variation needed along the path, at least
$(A_1+1)n$, requires at least $A_1 n$ jumps.

Call a schedule bad if the outer bound $|e|\le n$ fails at the
terminal time or if \emph{some} possible surviving backward path
has fewer than $A_1n$ jumps. Both tests depend only on the schedule.
The current $J_Z$ need not be visible there. A short path rules
out~\eqref{eq:16} for every realization of the hidden directions,
by the preceding variation bound. Hence the probability of a bad
schedule is at most the failure probability in~\eqref{eq:16},
which is exponentially small. We have imposed no condition on the
hidden coins.

At restart the indices lie in $[0,n]$. On a good schedule the terminal
list has length at most $n$ and $|e|\le n$, so any surviving path has
absolute displacement at most $3n$. For either bias, a union bound
over all possible jump counts $k\ge A_1 n$ bounds the probability
of survival from a given index by $\sum_{k\ge A_1 n}2e^{-c_\theta k}$. Indeed the first
$k$ independent path coins must have displacement at most $3n$ for
some such $k$. The random count need not be independent of the coins.
We fix $A_1$ large enough that the sum is at most $\theta^{5n}$ even
with displacement bound $5n$, and only then fix $C_2$ in~\eqref{eq:16}.

On good schedules the right side of~\eqref{eq:15} is at most 2
and remains so under subsequent averaging. The expected number of
scheduled steps in a polynomial time horizon is polynomial. A union
bound therefore gives, with probability tending to one from time
$C_2n$ onward,
\begin{equation}\label{eq:17}
 \begin{aligned}
 &K\text{ can rise only within }C\log n\text{ of }e,\\
 &K\text{ can fall only within }C\log n\text{ of }f .
 \end{aligned}
\end{equation}
Indeed a left deletion of a one at rank $e+1$ with $K-(e+1)\ge h$ requires
$V_{e+1}\ge\theta^{-h}(\theta^{-1}-1)$. For the other end reflect and complement
all chains and apply the same proof with exchanged reverse rates. For initially
sorted marks~\eqref{eq:17} holds from the start. For the reflected estimate the
new ranks are $1-i$ in terms of the old ones. Its left and right endpoints are
$-f,-e$, and its threshold is $-K$. The expectation bounds are conditional on the
schedule alone. In particular the use of~\eqref{eq:16} needs no bound on an
exponential moment of a product current.

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<9\baselineskip\newpage\fi
\begin{lemma}[Equal masses]\label{equalmass}
Suppose two target configurations between common outer chains $L,H$
have equal mass. Run them with the same arrows. For a sufficiently
large constant $C_2$, the probability that neither target has an
exceptional deletion during $[0,C_2 n]$ and yet the targets differ
at the end of the interval is $o(1)$, uniformly over these initial
configurations.
\end{lemma}

\begin{proof}
Equal masses give a common $K$, which stays fixed until the first
exceptional deletion in either target. Consider the absolute difference
\[
 |\theta^{-S_i^{(1)}}-\theta^{-S_i^{(2)}}|
\]
killed at every index at that first deletion, so that it remains zero
thereafter. The endpoint differences vanish. At a sort the conditional
mean of the difference is at most the average of its two neighbors with
probabilities $1/(1+\theta),\theta/(1+\theta)$. In detail the right sort gives
$\max(S_{i-1},S_{i+1}-1)$ and the left sort $\min(S_{i-1}+1,S_{i+1})$. They are
increasing. Apply them to coordinatewise maxima and minima of the two prefix
paths, themselves valid paths, and subtract their two linear conditional means for
the exponential. At boundary operations surviving differences are preserved or
killed and new ones vanish.

For arbitrary initial outer words we may start $Z$ anywhere between
them. By height contraction, each of the three input currents differs
from its stationary counterpart by at most $n$. In defining bad
schedules we now allow $|e|\le3n$, hence displacement at most $5n$.
With $A_1$ fixed for this displacement, take $C_2$ large enough to
absorb the two input errors in $J_Z-J_L$. The bad-schedule probability
is still exponentially small, uniformly in the initial words.

On every good schedule the conditional mean of each killed difference
at the end is at most $\theta^{-n}\theta^{5n}$ by the opposite-bias
survival bound. If neither target has an exceptional deletion and the
words still differ, some difference is at least $\theta^{-1}-1$.
The probability of this intersection is thus at most
$Ce^{-cn}+n\theta^{-n}\theta^{5n}/(\theta^{-1}-1)=o(1)$.
Killing lets us average over the original sort coins throughout.
\end{proof}

\subsection{Reflected mass from arbitrary starts}\label{projection}

The moving projection in Shmalo~\cite[Section~6, Proposition~6.1]{shmalo}
starts with sorted marks for the extremal comparisons. Estimates
\eqref{eq:15}--\eqref{eq:17} let us start the same projection after
a deterministic delay for any initial word. After the first $Cn$
units the target lies between $L,H$ with exponentially high probability.
Compare it to the empty copy at the lower
product rates and the full copy at the upper product rates, and
use \secref{noise}. Allow another $C_2 n$ for~\eqref{eq:17}. Thus at a
deterministic $t_0=O(n)$ one may start the following description with arbitrary
random mass in $[r-o_{\Pr}(1),b_*+o_{\Pr}(1)]$ after division by $n$. Failure
probabilities in these comparisons are uniform. Label ranks from the beginning of
the ordered comparison and translate their indices at $t_0$ if needed.

For a step driving path $F$ from zero, start a scalar at $x\in[r,b_*]$. At each
jump project the previous scalar onto $[r-F,b_*-F]$ using the new $F$, then add
$F$ to the resulting scalar to obtain the output at that time (the next projection
uses the scalar \emph{before} this addition). Denote the output by $\Gamma_x(F)$.
Projection onto $[l_0,r_0]$ is 1-Lipschitz in the triple of endpoints and argument
for the sup norm. Common refinement of grids shows the output is Lipschitz in
initial point and driving path, with bound $|\Delta x|+2\|\Delta F\|_\infty$. This
defines it for continuous paths too.

For continuous inputs the scalar correction has bounded variation because on
intervals of oscillation less than $w$ all the projection intervals intersect, so
corrections are monotone there. A finite such partition exists, and the
oscillation estimate gives continuity. Increases and decreases occur only at the
lower and upper walls respectively by uniform approximation. These conditions
identify normal reflection, since for two solutions driven by the same path the
differential of the squared difference is nonpositive.

The successive projections of $K$ onto $[e,f]$ from its value at $t_0$ track the
true $K$ within $C\log n+2$ by~\eqref{eq:17}. For the induction at a jump, an
unchanged $K$ remains inside the new interval, and an increase or decrease ends
close to the corresponding wall, so an error directed away from that wall cannot
grow and the other error is bounded by the wall distance. Equivalently $b_*-K/n$
projects onto $[b_*-(|H|-|L|)/n-e/n,b_*-e/n]$. Since $|X|=|H|+e-K$, uniform
concentration of both outer masses and projection stability give, on bounded
diffusive intervals with $n^2t\ge t_0$,
\begin{equation}\label{eq:18}
 |X(n^2t)|/n=\Gamma_{x_n}(B_n)(t)+o_{\Pr}(1), \qquad
 x_n=\operatorname{clip}_{[r,b_*]}(|X(t_0)|/n).
\end{equation}
Here the error is uniform for $t_0/n^2\le t\le T_0$ at any fixed
$T_0>0$. Indeed, replacing the driver up to $t_0/n^2$ by zero and
subtracting $B_n(t_0/n^2)$ thereafter costs $o_{\Pr}(1)$ by tightness
and the projection estimate.

The driver may be restarted at $t_0$ with fresh independent product samples
without changing it by more than $o_{\Pr}(1)$, uniformly by height contraction.
Therefore along every subsequence on which $x_n$ converges in law to $\mu$, the
limiting mass evolves by reflected Brownian motion from $\mu$ independent of the
driving Brownian motion.

For completeness we recover the endpoint and stationary limits
of~\cite[Theorem~1.2]{shmalo}. For the empty and full starts the
limiting initial points are $r,b_*$. To verify
the empty-start assertion compare below by $L$ after the first comparison interval
and above by the target started at $L(0)$, with initially sorted marks, so the
same projection estimate holds for this upper copy from zero time. Reverse the
comparison for the full start.

For this reflected motion the eigenfunctions $\cos(k\pi(x-r)/w)$ have expectations
multiplied by $\exp(-D_* k^2\pi^2t/w^2)$, by It\^o's formula and zero derivatives
at the endpoints. Polynomial approximation in the first cosine gives uniqueness
from these moments. In particular the stationary mass fraction tends to uniform on
$[r,b_*]$, since a limit from stationary starts in~\eqref{eq:18} must be
invariant, so all its nonconstant cosine moments vanish.

\subsection{\texorpdfstring{F\kern0.04em r}{Fr}om nearby counts to identical configurations}\label{equalize}

Shmalo~\cite[Lemma~7.1 and Section~7]{shmalo} removes the final
discrepancies in an extremal coupling, giving the Brownian range
upper bound. For the sharp bound we must couple words selected by
their masses. Two counts in the same interval of width $\zeta n$
can still differ by many particles. We use part of a short diffusive
interval to remove most of this gap, then a weaker perturbation to
correct it one particle at a time.

At a positive diffusive time we couple two histories from the preceding
construction, with any dependence between their pasts. We now discard
$Z$. Each copy retains its own triple $(L,X,H)$, with $X$ the target.
Fix a remaining time $h n^2$, $h>0$, and $0<\rho<w/4$. Write $M_i$ for
the event that the mass fraction of target $i$ starts this interval
in $[r+2\rho,b_*-2\rho]$. The selection event $S$ requires both margins
and a difference of at most $\zeta$ between the mass fractions.

The two triples receive the same fresh arrows. In the first $Cn$ time
units the two lower chains coalesce, as do the two upper chains, with
probability tending to one by \secref{noise}. The changes in mass
fraction are $o_{\Pr}(1)$ by~\eqref{eq:18}. Thus the probability of
selection with a remaining gap greater than $2\zeta n$ is $o(1)$.
Among selected pairs with unequal counts we designate the lighter
target for possible extra births. All other pairs evolve without a boost.

Let $B_i$ be the event that during the remaining interval target $i$
loses the interior margin $\rho$, fails to lie between its own outer
chains or undergoes an exceptional deletion. For the original laws,
$\sum_{i=1}^2\Pr(M_i\cap B_i)$ is at most
\begin{equation}\label{eq:19}
 o(1)+C\,\Pr\left(\sup_{0\le u\le h}|B(u)|\ge \rho/4\right),
\end{equation}
where $B$ is the limiting Brownian driver. Indeed, by~\eqref{eq:18}
and the oscillation bound for reflection, loss of the margin requires
a driver fluctuation of at least $\rho/4$ up to a vanishing error.
The preliminary ordering fails with probability $o(1)$ and otherwise
persists. While the margin holds, concentration of the outer masses keeps $K$
a distance of order $n$ from both endpoints, so~\eqref{eq:17} excludes
exceptional deletions with high probability. On any ordered interval
the current increments satisfy
\[
 \begin{aligned}
 J_L-J_X&=\#\{\text{left deletions of ones}\},\\
 I_H-I_X&=\#\{\text{right deletions of zeros}\}.
 \end{aligned}
\]
At the left, a common birth fills the lower bit alone in the pair $(L,X)=(0,1)$
and a common death removes the upper bit alone. Each raises $J_L-J_X$ by one. At
the right the same check applies to $(X,H)$ after reflection.
Thus in the absence of exceptions the target has the input increments
of $L$ and output increments of $H$.

\paragraph{Cost of extra injections.}
In the quadratic bound under Liggett's condition,
Shmalo~\cite[pp.~5--6]{quadratic} perturbs a boundary density by
order $1/n$, merges Poisson streams and estimates a likelihood ratio.
Here the perturbation must stop when the counts agree, and its cost
must vanish as the width of the matched intervals tends to zero.

Write $a_1=A(r)$ and $a_2=A(b_*)-A(r)>0$. Ordinarily the left birth
streams have rates $a_1$ for the whole triple and $a_2$ for $H$ alone.
Before each fresh block a decision based on both pasts specifies the
active subinterval and the rate $0\le u_n\le a_2/2$. In the designated
copy we independently reassign each excess ring on this subinterval
to the common stream with probability $u_n/a_2$. Thus $L$ and $X$ gain
the same attempts. Both copies use the same union of streams for $H$
and share every right boundary clock.

For each copy separately, compare its law with the ordinary law on
the following projected history. We observe the starting triple,
its evolution, the two \emph{effective} birth streams after reassignment
and the unchanged clocks driving that triple. We forget the original
labels, the thinning marks, the other copy, the decisions and the
samples used below to estimate potential gains. Keeping the old labels
could reveal a birth in $L$ at a ring labelled for $H$ alone, an event
of zero probability under the unmodified rule. On the projected history
the total variation cost is at most
\begin{equation}\label{eq:20}
 C\left(\int_0^{h n^2}\bar u_n(t)^2\,dt\right)^{1/2},
\end{equation}
where $\bar u_n$ is a deterministic envelope for the rate, taken as
zero outside possible active periods. Conditional on the full past
and the block decision, Poisson splitting and superposition give
independent effective streams of rates $(a'_1,a'_2)=(a_1+u_n,a_2-u_n)$
on the active part and $(a_1,a_2)$ elsewhere. The other clocks retain
their independent laws. The same deterministic rule reconstructs the
triple in both experiments. Over an active interval of length $b$ the
relative entropy with respect to the ordinary block law is
$b\sum_{i=1}^2[a'_i\log(a'_i/a_i)-a'_i+a_i]\le Cb u_n^2$.
Given only the projected past, the block law is a mixture over the
omitted past and decisions. Convexity gives the same bound with the
squared envelope integrated over the block. The initial marginals
agree, so the entropy chain rule and Pinsker's inequality yield
\eqref{eq:20} separately for each copy.

In the joint construction,
$S\cap(B_1\cup B_2)\subseteq(M_1\cap B_1)\cup(M_2\cap B_2)$.
Each event on the right is observable in one projected history.
Thus~\eqref{eq:19} bounds the selected failures after adding the two
costs in~\eqref{eq:20}. The Brownian event only bounds a probability
under the original laws. We never condition on selection, and account
for coalescence of the two pairs of outer chains separately.

\paragraph{Matching the counts exactly.}
We reserve the last $C_2 n$ units of time for Lemma~\ref{equalmass}.
In each of two successive intervals of asymptotic length $h n^2/3$
we use whole blocks of length $(2C_3+1)n$ for a sufficiently large
integer $C_3$. Each block starts with $C_3 n$ units of ordinary
evolution, followed by a possible boost for $n$ units and a drain
of $C_3 n$ units without a boost. The common arrows drive both
copies without modification in the time left over.

Both lower chains agree at the start and end of every block with probability
tending to one, even for the whole list of blocks, by \secref{noise} on the
unmodified intervals and a union bound. When the lighter copy is boosted, its
lower process dominates the ordinary lower process and the right outputs have
nonnegative difference. At block end the additional \emph{input} equals that
output difference by mass conservation. By the preceding exact input and output
identities, this nonnegative integer gain is exactly the increase in its target
mass relative to the other target over the block.

To analyze the stopping rule, assign a potential gain to every block,
including those after stopping, at the deterministic rate for its
portion. In each block a fresh independent lower state drawn from the
product law starts two copies on that block's diagram, one with the prescribed
potential boost in the middle and one without. Their output differences
$G$ are independent across blocks. On the event of coalescence during
all initial and drain periods and of no marginal failures, every gain
used agrees with its potential value. The potential gains satisfy
\begin{equation}\label{eq:21}
 \begin{aligned}
 0\le G&\le\#\{\text{extra attempts}\}\sim\mathrm{Pois}(n u_n),\\
 \Pr(G\ge1)&\ge c n u_n\qquad(0<n u_n\le 1).
 \end{aligned}
\end{equation}
For the latter, condition on exactly one extra attempt. Its time is independent of
the ordinary lower path, as it comes from an independent thinning of a channel
unused by that path. The probability of success at its site and eventual right
deletion is $(1-r)H_L\ge c_1>0$ by \secref{noise}. Failure of deletion by the end
of the drain has exponentially small probability by the same product coalescence
bound. This proves~\eqref{eq:21} for large $n$. The gain is measured at the right
and cannot exceed the number of additions even on failure of the drain.

In the first portion choose $u_n=\eta/n$, $0<\eta<1$, and boost until the
remaining gap is at most $\lceil\log^2 n\rceil$ at a block boundary. With
probability tending to one every such gain is at most $\log^2 n$ by Poisson tails.
There are asymptotically $h n/(3(2C_3+1))$ blocks in this portion.
By~\eqref{eq:21} and the independent Bernoulli lower tail, their total available
gain exceeds $c_2 h\eta n$ with probability tending to one for some $c_2>0$.
For $2\zeta<c_2 h\eta$ this suffices to reach the small gap.
The stopping threshold is at least as large as any single gain on the
event just described, so the lighter target cannot overtake the other.

In the second portion use $u_n=n^{-8/5}$ until equality. The probability of any
double attempt in such a block summed over all blocks is $O(n^{-1/5})$, whereas
the total number of successful blocks exceeds $\log^2 n$ with probability tending
to one by~\eqref{eq:21}, since its mean is at least a constant times $h n^{2/5}$.
Hence exact equality is reached. On unboosted blocks after stopping, equal counts
remain equal by the input and output identities and common outer paths.
Formula~\eqref{eq:20} costs at most $C\eta\sqrt h+o(1)$. The policy can be
disabled whenever its prescribed order or equality prerequisites fail, keeping the
same cost bound.

At the start of the reserved deterministic interval, condition on the
past. If both targets lie between common outers and have equal mass,
Lemma~\ref{equalmass} applies uniformly with fresh arrows.
Its proof may introduce a fresh intermediate chain $Z$ between the
outers at this time. The probability of final disagreement
\emph{and} no exceptional deletion in this interval is $o(1)$.
Exceptional deletions are already among the marginal failures. Including
the outer coalescence errors, the joint probability of selection and
final disagreement is bounded by~\eqref{eq:19} plus $C\eta\sqrt h+o(1)$.
Returning the two final marginals to their original laws costs at most
another $C\eta\sqrt h+o(1)$ by~\eqref{eq:20}.

\subsection{Matching the upper and lower bounds}\label{match}

A fixed finite partition suffices for matching, since its endpoints
have zero mass under the positive-time limiting laws. Work in
normalized time $s n^2$. From an arbitrary sequence of initial words,
possibly maximizers, pass to a subsequence along which $x_n$
in~\eqref{eq:18} converges in law to $\mu$. At $(s-h)n^2$, $0<h<s$, partition the
selected interior into bins of mass fraction of width at most $\zeta$.
Match each bin to its stationary counterpart with the smaller of
the two bin probabilities, sampling the histories conditionally in
each match and coupling the remainders arbitrarily. The unmatched
probability in the limit is at most the
TV of the two limiting mass distributions plus the stationary mass
outside the selected interior. Indeed the sum of the smaller bin
probabilities dominates the integral of the smaller density over
the interior in the limit. This costs at most $4\rho/w$ in addition
to the TV. The construction of \secref{equalize} couples the matched pairs.
By the coupling inequality and the triangle inequality, the original
word distance is bounded by the unmatched probability, the joint
probability of a match and final disagreement, and the two marginal
costs of the perturbation.

First let $n\to\infty$ at fixed $h,\rho,\eta$ and fixed partition.
Next let $\eta\downarrow0$, refining the partition for each choice
so that $2\zeta<c_2h\eta$. Finally let $h\downarrow0$ and then
$\rho\downarrow0$. In this order the Brownian tail in~\eqref{eq:19}
vanishes. The positive-time kernels are continuous in TV by absolute
and locally uniform convergence of the cosine series. This proves the
upper bound by the TV of reflected motion from
$\mu$ versus uniform at time $s$.

Rescale the mass interval to $[0,1]$. The density from $x$ is
\[
 k_s(x,z)=1+2\sum_{m\ge1}\exp(-D_*m^2\pi^2s/w^2)\cos(m\pi x)\cos(m\pi z).
\]
The TV from any $x$ is bounded by that from zero. Indeed $k_s(x,z)$ is the average
of $k_s(0,z+x)$ and $k_s(0,z-x)$, using the even extension of period two.
Integrating the absolute difference from 1 over one period gives the claim by
translation and convexity. The same holds for mixtures.

For the reverse inequality only the weak mass limits of
Shmalo~\cite[Theorem~1.2]{shmalo} are needed. Let $\mu_s$ be either
endpoint law at time $s$ in these coordinates and $\nu$ uniform.
For any continuous $g$ on $[0,1]$ with $|g|\le1$, the test given
by $g$ of the rescaled mass bounds the liminf of the distance from
that extreme start below by $\tfrac12|\int g\,d(\mu_s-\nu)|$. We extend $g$ constantly beyond
each endpoint. By regularity the supremum is
$\|\mu_s-\nu\|_{\tv}$, the same at either end by reflection. This
deduction uses no convergence in TV of a discrete mass to a density.
The bounds agree, and physical time replaces $s$ by $vs$.
Finally, with $\lambda=\pi^2 v j(r)/w$ and $s\ge1$,
\[
 \left|\mathcal D(s)-e^{-\lambda s}
             \int_0^1|\cos(\pi u)|\,du\right|
 \le \sum_{m\ge2} e^{-\lambda m^2 s}=O(e^{-4\lambda s}).
\]
The integral is $2/\pi$, which proves Theorem~\ref{coex}.

At finite size a uniform cut with independent Bernoulli phases on the
two sides can give a different law. For example take normalized $p=2,q=1$,
$\alpha=\beta=1/4,\gamma=\delta=0$, $n=2$. The relative stationary weights on
$00,01,10,11$ are $4,4,3,4$, respectively, by balance. Thus $\pi_2(00)=4/15$.
Giving the three possible cuts equal weight and using independent Bernoulli phases
of densities $1/4,3/4$ instead gives probability $(1+3+9)/48=13/48$ of $00$.
Uniformity used in the proof is a limiting statement.

\section{Gaussian cutoff in the pure phases}\label{ballistic}

\subsection{\texorpdfstring{T\kern0.04em w}{Tw}o observation times}\label{mechanism}

On the coexistence line the two phases carry the same current.
In low density the current difference drives the last discrepancies
towards the exit. The two ends of the rank list
record different parts of this motion. For $a>\max(1,b)$ put
\[
 \begin{gathered}
 r=\ell,\qquad z=\max(y,1/2),\qquad w=1-2r,\qquad w_z=2z-1,\\
 \Delta=j(z)-j(r)=\frac{w^2-w_z^2}{4},\qquad c=\frac{w}{\Delta}.
 \end{gathered}
\]
Thus $0<r<1/2\le z<1-r$, and $c\ge4/w$. In high density $b>\max(1,a)$ use
$r=1/(1+b)$ and $z=\max(1/2,a/(1+a))$ instead. Let
\[
 \Sigma^2=(c-2/w)j(r)w+c j(z)w_z>0 .
\]
We will prove in physical time, with $\Phi$ the standard normal distribution function,
\begin{equation}\label{eq:22}
 \begin{aligned}
 d_n\left(\frac{cn+x\sqrt n}{v}\right)
   &\longrightarrow\Phi\left(-\frac{\Delta x}{\Sigma}\right),\\
 t_{\mix}^{(n)}(\varepsilon)
   &=\frac{cn+(\Sigma/\Delta)\Phi^{-1}(1-\varepsilon)\sqrt n
          +o(\sqrt n)}{v}.
 \end{aligned}
\end{equation}
The full start in low density and the empty start in high density attain this
profile. The maximum defining $d_n$ ranges over all words, including those that
depend on $n$.

The traversal time $\tau=n/w$ of one characteristic is only part of the delay.
There are two different observations to make in the graphical coupling. The number
of ranks discarded from the left is governed by the \emph{maximum} of an input
difference, attained to the required accuracy at $\tau$. The right endpoint of the
list is governed by the output difference at the testing time $t$.
At the cutoff scale the four times are ordered as
$0<\tau<t-\tau<t$. The output records low-density input only up
to $t-\tau$, and the part up to $\tau$ cancels against the first
observation. Thus only the input increment over $[\tau,t-\tau]$
survives, of limiting length $c-2/w$ on the scale $n$. The
high-density output, when present, contributes over all of $[0,t]$.

For example at $p=2,q=1,\alpha=1/4,\beta=1,\gamma=\delta=0$, one has
$r=1/4,z=1/2$. A characteristic crosses in $2n$, while the center in~\eqref{eq:22}
is $8n$. In general the ratio of the center to $\tau$ is $w^2/\Delta\ge4$. The
other reservoir changes even the leading constant when $y>1/2$ in low density.

We return to normalized rates. A bound $X_n\le a_n+o_{\Pr}(\sqrt n)$
means that the positive part of $X_n-a_n$ is $o_{\Pr}(\sqrt n)$.

\subsection{A characteristic current estimate on the line}\label{characteristic}

An error of order $\sqrt n$ in the crossing time could shift the
whole profile. To get a smaller one-sided error we first study
the current of a step on the integer line. Heights evolve by
$h_x(t)=h_x(0)+J_x(t)$. The product height $P^u$ has independent
initial bits of density $u$ and is pinned at cut zero,
$P^u_0(0)=0$. The step $W^k$ fills the sites through $k$ and is
pinned at its own cut, $W^k_k(0)=0$. Thus $W^k_i(0)=(k-i)_+$.

\begin{lemma}[Step current]\label{step}
For each fixed $u\in(0,1)$ there exist $C,\xi>0$ such that whenever
$|x-(1-2u)t|\le 2$, we have
\begin{equation}\label{eq:23}
 \Pr\big\{ W^0_x(t)>j(u)t-u x+C t^{46/100}\big\}\le C t^{-\xi}, \qquad t\ge2 .
\end{equation}
\end{lemma}

This is a weakening of the two-sided bound in Aggarwal, Corwin and
Ghosal~\cite[Proposition~B.2, (B.8)]{acg}. With $R-L=1$, their
height (2.2) for step data counts particles strictly to the right
of $x$, as does $W^0_x(t)$. The difference of the two centerings is
$(t-x)^2/(4t)-[j(u)t-ux]=(x-(1-2u)t)^2/(4t)\le1/t$.
For fixed $u$ the velocity is in a compact subinterval of $(-1,1)$
for large $t$. A deviation parameter proportional to
$t^{46/100-1/3}$ gives~\eqref{eq:23}, enlarging $C$ for bounded times.

\begin{proof}
For a direct proof of the upper tail, we use two nearby product densities
to locate contacts on opposite sides of the origin. Color-position
symmetry will let us read the entire family of step heights,
jointly in the starting cut, from a single step process.

All line constructions below can be performed first on large finite intervals. For
a given bond, dependence through $m$ neighboring bonds within time $t$ requires an
ordered sequence of rings of probability at most $(C t)^m/m!$ after summing over
nearest-neighbor directions. Thus buffers of length $K t$ with $K$ sufficiently
large cost $O(e^{-c't})$, even for polynomially many observations and initial
states.

The same reasoning applies to an entire history at a fixed cut, as one can trace
the first influence there. Fixed-rate boundary rings need not be traced past the
first visit to a boundary. This proves stabilization on the line and permits
passage from finite systems. Product stationarity follows, for instance,
by taking larger product open systems. On a closed segment with exterior
cuts $-M,M$ the sites are $-M+1,\ldots,M$. There are no boundary arrows,
so the heights at both exterior cuts remain fixed at their initial values.

\paragraph{\texorpdfstring{V\kern0.04em a}{Va}riance on a characteristic.}
Let $Q_t$ be the position of a single
discrepancy started at site zero with the other bits independent of density $u$.
Its jump count is dominated by a Poisson process of rate $2(p+q)$. The stationary
current identity of Bal\'azs and Sepp\"al\"ainen~\cite[Theorem~2.1]{balazs} reads
\begin{equation}\label{eq:24}
 \Var P^u_x(t)=j(u)\,\E|Q_t-x| .
\end{equation}
Indeed, subtract the height increment from $(-m,0)$ to $(x-m,t)$ from the one from
$(0,0)$ to $(x,t)$. The difference is the initial mass on $(-m,0]$ minus the final
mass on $(x-m,x]$. Each has variance $m j(u)$. The covariance is
$j(u)\E(m-|Q_t-x|)_+$ by conditioning each initial bit and using translation
invariance. As $m\to\infty$ the two height increments have vanishing covariance by
disjoint finite approximations, with bounded fourth moments at fixed $t,x$ by the
Poisson bound on current. This proves~\eqref{eq:24}.

Bal\'azs and Sepp\"al\"ainen~\cite[Theorem~1.1]{balazs} give the
stronger estimate $\E|Q_t-(1-2u)t|=O(t^{2/3})$ after rescaling
time. For~\eqref{eq:23} the following elementary bound suffices,
uniformly for $u$ in compact subsets of $(0,1)$. Couple products at
$u$ and $u+d$ by common uniforms,
$d=t^{-1/6}$, and condition on a discrepancy at zero. Put a single one on this
rank in the otherwise lower chain. Number the rank zero at site zero, so the index
of the last discrepancy through a cut $i$ at time $t$ is
\[
 R_i(t)=P^u_i(t)-P^{u+d}_i(t).
\]
Indeed the current difference tracks the ranks because
$P^u_0(0)=P^{u+d}_0(0)=0$. At $i=\lfloor(1-2u-2d)t\rfloor$
the unconditioned mean is at most
$-d^2t$ and the variance is $O(t)$ by~\eqref{eq:24} and the Poisson bound. After
the conditioning, the probability of $R_i(t)>-d^2t/2$ is at most $C/(t d^5)$. On
the complementary rank event,~\eqref{eq:1} bounds the probability of the marked
discrepancy lying through $i$ by $C\theta^{d^2t/2}$, allowing a constant for
rounding. Apply~\eqref{eq:1} on closed segments and then pass to the line. The
marked discrepancy has exactly the ordinary single-discrepancy law, since
conditioning only fixed the two bits at zero.

The opposite tail follows by particle-hole reflection with the lower density
$u-d$. A Poisson tail beyond a sufficiently large multiple of $t$ gives
\[
 \E|Q_t-(1-2u)t|\le C t^{5/6}.
\]
In particular $P^u_x(t)$ has mean $j(u)t-u x$ and variance at most
$C(t^{5/6}+|x-(1-2u)t|)$. All statements with $d$ are for large $t$ so that the
densities are admissible.

\paragraph{A minimum over initial cuts.} On a closed interval take two ordered
slope words $L\le H$ with arbitrary integer height offsets. Start a third height
at their pointwise minimum and use the same arrows. At any specified time, except
with probability at most $C(m+1)\theta^b$ on a segment of length $m$, the evolved
minimum lies within $b$ of the minimum of the two evolved heights, uniformly in
space. To verify this, the height of $L$ minus that of $H$ increases by one at
each discrepancy. If it has constant weak sign initially the claim is exact, by
the fixed outer heights.

Otherwise let its leftmost value be $-K$. The middle bits on the discrepancies
start as $K$ zeros followed by ones. The total number of ones is conserved. At the
cut after $i$ discrepancies the downward error is $S_i-(i-K)_+$. For $i\le K$ this
is bounded by $S_K$ and for $i\ge K$ it cannot increase. Initially $V_i=0$ for
$i\le K$ and $0\le V_i\le1$ thereafter. The conditional averaging
of \secref{marks} with fixed endpoints gives $\E V_K\le1$, and
$V_K=\theta^{-S_K}-1$. Thus $\Pr(S_K>b)\le C\theta^b$. The case $K$ at an endpoint
is immediate.

This bound holds at the observation time even if the marks have
ceased to be sorted. For any initial profile $h(0)$ the minimum of
$h_k(0)+W^k(0)$ over all cuts $k$ equals $h(0)$ because its slopes
are bits. Evolution need not preserve this equality. For instance,
the word $01$ has heights $(0,0,-1)$. A left arrow lowers the middle
height to $-1$ while leaving each shifted step unchanged. The minimum
of the evolved steps still has middle height zero.

The evolved initial minimum lies below every evolved step by height
order. To bound the error, bisect the ordered list of cuts recursively.
The two minima at a split have ordered bits. Indeed, within each
group the bits lie between those of its extreme step words, since a
minimum preserves the common bit wherever these extremes agree.
At each node evolve the initial minimum itself. The two-child estimate
with $b=C'\log(m+2)$ holds simultaneously at the specified time over
all nodes except with probability $O(m^{-3})$, by a union bound.
Taking a minimum is a contraction in the sup norm. Induction over
the logarithmic depth therefore bounds the error by $C\log^2(m+2)$.

For the line comparison, set $M=\lceil Kt\rceil$ with $K$ large,
close the segment at cuts $-M,M$ and evaluate at $x$ as in~\eqref{eq:23}.
Finite propagation gives
\begin{equation}\label{eq:25}
 0\le\min_{|k|\le\lceil Kt\rceil}\big(P^s_k(0)+W^k_x(t)\big)-P^s_x(t)
 \le C\log^2(t+2)
\end{equation}
with probability $1-O(t^{-3})$. The lower inequality is pathwise.
The upper inequality controls the cost of taking the minimum
\emph{after} evolution at this fixed time.

\paragraph{Locating two contacts.} Set $R=t^{73/100}$, $d=R/t$, and use two
independent initial products of densities $s=u\pm d$ with the common arrows. Put
$y_s=x-(1-2s)t=\pm2R+O(1)$. For either product a minimizing cut in~\eqref{eq:25}
satisfies
\begin{equation}\label{eq:26}
 |k-y_s|\le R,\qquad W^k_x(t)\le j(u)t-u(x-k)+C t^{46/100}
\end{equation}
except with probability $O(t^{-\xi})$. Here are the error estimates. Also
introduce products of densities $s'=s\pm d/2$. All these product heights at
$(x,t)$ are within $t^{45/100}$ of their means except with probability
$O(t^{-1/15})$ by~\eqref{eq:24} and the strengthened variance bound. For every
initial product involved we can require
\[
 |P^s_k(0)+s k|\le (d/100)(R+|k|),\quad |k|\le\lceil Kt\rceil
\]
and likewise at $s'$. The failure probability is exponentially small in $d^2 R$ up
to a polynomial factor, by the independent binomial bound and a union bound. Since
the step through $k$ raised by $P^{s'}_k(0)$ dominates the
initial product profile at density $s'$, height order gives
\[
 P^s_k(0)+W^k_x(t)-P^s_x(t)
 \ge P^{s'}_x(t)-P^s_x(t)+P^s_k(0)-P^{s'}_k(0).
\]
The deterministic part on the right is $(s'-s)(k-y_s)-(s'-s)^2t$. For $|k-y_s|>R$
choose the sign toward $k-y_s$. This is at least $d|k-y_s|/4$, and the displayed
errors together are smaller than this by a fixed fraction for large $t$, since
$dR=t^{46/100}$. Such a cut cannot minimize by~\eqref{eq:25}. For a minimizing cut
in this range use~\eqref{eq:25} with the product at $s$. Changing the
deterministic expression $j(s)t-s(x-k)$ to the one in~\eqref{eq:26} costs $O(dR)$.
This proves~\eqref{eq:26}.

\paragraph{Reversing the permutation.} Jointly in $k$, the variables $W^k_x(t)$
have the law of $W^0_{x-k}(t)$. This is a case of the color-position symmetry of
Borodin and Bufetov~\cite[Theorems~2.2 and 3.1]{bb}. To see it directly, assign distinct initial labels
in increasing order on a closed segment, and apply each right arrow by placing the
smaller label on the right and each left arrow by placing it on the left.
Thresholding at $k$ gives the step processes simultaneously.

The resulting permutation $\sigma$ of labels in position order has the law of its
inverse. Indeed swapping adjacent positions at rate $p$ on an increasing pair and
$q$ on a decreasing pair commutes, as a generator, with swapping a specified pair
of consecutive labels at the same rates according to the order of their positions.
If the two labels occupy exactly the two positions the two local generators
coincide on the two-state orbit. Otherwise neither operation alters the rate of
the other and position and label transpositions commute. The sums of these two
families of generators have identical first action on the identity point mass.
Commutation gives equality of all powers there.

Inversion interchanges the two generators, proving the symmetry. Now $W^k_x$
counts labels $\le k$ to the right of $x$.

For clarity, write $\sigma(i)$ for the label at position $i$. The counting
identity before reflection is
\[
 \#\{i>x:\sigma(i)\le k\}=\#\{j\le k:\sigma^{-1}(j)>x\}.
\]
After replacing $\sigma^{-1}$ in law by $\sigma$, the expression on the right uses
the same step at $x$ simultaneously for all $k$. Reflection about cut $x$ maps the
hole count through $k$ to the particle count beyond cut $x-k$ relative to the new
origin.
Passing to the line proves the joint law, including the additive height constants.

It follows from~\eqref{eq:26} that with high probability the single step $W^0$ has
an upper bound $j(u)t-u i+C t^{46/100}$ at some cut on each side of $x$, within
$4R$. Compare it to a fresh initial product of density $u$ using the same arrows.
The positive occupation differences of the step against that product precede all
negative ones initially and forever, since signs cannot pass. Thus $W^0-P^u$
decreases and then increases in space, and its value at $x$ is bounded by the
larger of its values at the two cuts. By stationarity and binomial concentration
the fluctuations of product height differences from $x$ within $4R$ are uniformly
$O(t^{45/100})$ with polynomially small failure probability. Indeed for those two
cuts $i_-<x<i_+$ we have
\[
 W^0_x(t)\le\max_{i\in\{i_-,i_+\}}\{ W^0_i(t)+P^u_x(t)-P^u_i(t)\}
 \le j(u)t-u x+C t^{46/100}.
\]
This proves Lemma~\ref{step} without any independence requirement
between the two contacts and the last product.
\end{proof}

\subsection{\texorpdfstring{T\kern0.04em r}{Tr}aversing a finite segment}\label{traversal}

For any initial word and any fixed bounded end rates, the height between cut $0$
at time zero and cut $n$ at time $\tau=n/w$ satisfies
\begin{equation}\label{eq:27}
 h_n(\tau)-h_0(0)\le j(r)\tau-rn+o_{\Pr}(\sqrt n) .
\end{equation}
The bound can hold simultaneously over initial words on one diagram. Indeed follow
the straight path of speed $w$ from the first point to the second. Between times
$b$ and $\tau-b$, $b=n^{1/4}$, divide the first half into intervals starting at
$s$ and ending at $(1+\lambda)s$ and use their time reflections in the second
half. Rounding the number of intervals up allows the common ratio
to be set so as to reach $\tau/2$ exactly, with $\lambda$ between
two small fixed positive constants. Round the cut positions to nearest integers. Every target cut is at
distance at least $K$ times its interval duration from either end for the large
$K$ in the finite propagation estimate, by choosing $\lambda$ sufficiently small.

At each starting cut the step pinned there at the actual height dominates the
entire current profile. Its increment at the next cut is bounded above
by~\eqref{eq:23} with probability tending to one simultaneously on the $O(\log n)$
intervals, by finite propagation and the polynomial tail. Errors sum to
$O(n^{46/100})$ by geometric summation. On the two omitted intervals, the spatial
change costs at most $O(b)$ by the bit constraint and the temporal change is
bounded by the attempts at an end, $O_{\Pr}(b)$. Summing the deterministic terms
proves~\eqref{eq:27}.

For a stationary product $L=X^{r,r}$, $I_L(\tau)-M_L(0)$ has the upper
bound~\eqref{eq:27} and mean exactly $j(r)\tau-rn$. Its centered value divided by
$\sqrt n$ has bounded second moment by~\eqref{eq:13} and the binomial variance.
Hence the positive part converges to zero in mean and the negative part has the
same expectation. We get equality in~\eqref{eq:27} up to $o_{\Pr}(\sqrt n)$ for
this product. Reflection gives the corresponding result for a product of density
$1-r$, namely
\begin{equation}\label{eq:28}
 J_{1-r}(\tau)-(n-M_{1-r}(0))=j(r)\tau-rn+o_{\Pr}(\sqrt n).
\end{equation}
These estimates apply on any deterministically translated time interval in stationarity.

\subsection{Product currents on linear time intervals}\label{linear}

On a time interval of length $O(n)$, the $O(n)$ variance remainder
from \secref{noise} is as large as the main term. We reduce it to
$O(\log n)$ by replacing the input with that of a logarithmic
segment. For fixed $0<u<1/2$, consider $m$ sites with left rates
$A(u),\gamma$ and right rates $p,0$. The stationary flux is
\begin{equation}\label{eq:29}
 j(u)+O(e^{-c' m}).
\end{equation}
This follows from Schmid and Yang~\cite[Theorem~1.6, part~(2),
(1.7)]{fan}. In right-rate-one units the fast cut has $b=0$ with
partner $-\theta$, and $a=(1-u)/u>1$, so $ab=0$. Their hypotheses
allow the zero reverse rate. Their estimate with $N=k=m$ on the first site
gives an exponentially small error from Bernoulli $u$. In our units
the mean input is $\alpha-(\alpha+\gamma)\E\eta_1$, which gives
\eqref{eq:29}.

For a direct derivation we allow the product of the two boundary
vectors to diverge at the desired parameter. In the notation of
\secref{stationary}, let $A_*=(1-u)/u>1$, let $c_-$ be its partner
root, and write $z_i(t)=t^i/\sqrt{P_i}$ for the right vector with
forward rate $1/(1+t)$ and zero reverse rate. For $t$ near zero the
left evaluation on $z(t)$ is
\[
 G(t)=1/(Q(A_* t)Q(c_-t)).
\]
Any word evaluation continues to $-1<t\le0$. Indeed $d z(t)=t z(t)$ and
$e'z(t)=(z(t)-z(\theta t))/t$ with a removable singularity. Hence each evaluation
is a finite combination of shifts and multiplications, analytic along this
interval. The boundary identities and unnormalized stationarity continue there as
well.

For $B>1$ the eigenvector of $C$ from \secref{entrance} with parameter $B$ has
evaluation on $z(t)$ equal to $G_B(t)=1/(Q(Bt)Q(t/B))$, and eigenvalue
$\lambda_B=2+B+1/B$. Decompose
\[
 G(t)=\sum_{B=A_*\theta^k>1,\ k\ge0} d_B G_B(t)+G_0(t).
\]
Cancellation of the simple poles at $1/B$ in decreasing order of
$B$ fixes the coefficients successively. The only poles in the
open unit disk have this form, and all poles
contributed there by a subtracted term are in the same list. In particular
$d_{A_*}=Q(A_*^{-2})/Q(c_-/A_*)>0$.

The remainder is meromorphic past the closed disk and has at most a simple pole at
$1$ on the circle. Its Taylor coefficients are bounded, by subtracting the
possible simple pole and using a larger circle. Thus it is the evaluation of a
bounded row on $z(t)$ for $|t|<1$. The contribution of this row to $Z_m$ is at
most $C_t4^m$ by the row and column sum bounds for $C$. The other terms evaluate
to $d_B\lambda_B^m G_B(t)$ by continuation of the eigenvector identity. At
$t=1/p-1=-\theta\in(-1,0)$ the leading coefficient is positive and all other eigenvalues
are strictly smaller. This proves~\eqref{eq:29} by the flux ratio for all
sufficiently large $m$, which suffices. This calculation retains the left death
rate throughout.

Let $L=X^{u,u}$ be stationary on $n$ sites. On its first
$m=\lceil K\log n\rceil$ sites we run $F$ from empty with the
same left rates and right rates $p,0$. A second short chain starts
in equilibrium at density $u$ with the same left rates and right
rates $1-u,0$. The three chains share the left and interior clocks.
At bond $m$ every rate-$p$ right arrow attempts removal in $F$.
Independent thinning with retention probability $(1-u)/p$ supplies
the attempts in the short product. In $L$ only actual forward
crossings remove a particle from the restriction, and reverse
crossings can only add one. Neither short chain has reverse crossings.

Consequently $F$ stays below both other words on these sites.
Its input exceeds both inputs by nondecreasing amounts, since the
left clocks are common. Each gap at time $T_1n$ has expectation at
most $m+CT_1n e^{-c'm}$ by~\eqref{eq:29} and height contraction
against a stationary copy of $F$. This also bounds the expected
supremum of each gap. For $K$ sufficiently large the bound is
$O(\log n)$, so the two product inputs differ by $o_{\Pr}(\sqrt n)$
uniformly on $[0,T_1n]$. The comparison $J_{\mathrm{chain}}\le J_F$
holds for every initial word on $n$ sites and all rates at the right
end of the long chain, with the same left and interior clocks.
Reflection gives the corresponding
high-density output comparison.

For the short product process the centered input on times $ns$, divided by $\sqrt
n$, converges to Brownian motion of variance rate $j(u)(1-2u)$. To check this, use
exactly the variance calculation in \secref{noise} with length $m$, giving
variance $ns(j(u)(1-2u)+O(e^{-c'm}))+O(m)$. The fourth moment and interpolation
argument there give tightness, and restarting independently at any finite
partition costs at most $m/\sqrt n$ per increment. The independent-increment
argument of \secref{noise} proves the stated convergence.

Two short systems on opposite ends can be made independent by taking independent
initial samples and using disjoint sets of clocks. Consequently for a low product
$L$ of density $r$ and a high product $Z$ of density $z>1/2$ driven by the same
nested streams,
\begin{equation}\label{eq:30}
 n^{-1/2}\big(J_L(ns)-ns j(r),\ I_Z(ns)-ns j(z)\big)
 \ \Longrightarrow\
 \big(\sqrt{j(r)w}\,B_1(s),\sqrt{j(z)w_z}\,B_2(s)\big)
\end{equation}
on every bounded time interval, for independent standard Brownian motions. Initial
dependence between the long products is harmless.

At half density the second coordinate vanishes in probability at any fixed or
deterministically varying bounded scaled time. For this estimate cut to length
$\lceil n^{2/3}\rceil$ retaining the right end by the variance comparison
in \secref{short}, and use~\eqref{eq:2}. Only the first coordinate needs
functional convergence in this last case.

\subsection{The empty-start and capacity currents}\label{capacity}

Let $D$ and $U$ be the empty and full copies of the target. Let $H$ start full
with the \emph{same right clocks} and the same left death rate, increasing the
left birth to a fixed $A_0$ large enough to exceed $A(z)$ and $A(s)$ throughout a
neighborhood of $1-r$. All products in the full segment use the original reverse
rates unless stated otherwise. Common uniforms order the initial product
samples. Put
\[
 \mathcal I(t)=
 \begin{cases}
 I_Z(t),&y>1/2,\quad Z=X^{z,z}\ \text{stationary},\\
 t/4,&y\le1/2 .
 \end{cases}
\]
We prove for $t=cn+x\sqrt n$ and every fixed $T_1>c$,
\begin{equation}\label{eq:31}
 \begin{split}
 \sup_{0\le s\le T_1n}|J_D(s)-J_L(s)|&=o_{\Pr}(\sqrt n),\\
 I_D(t)&=J_L(t-\tau)+j(r)\tau-rn+o_{\Pr}(\sqrt n),\\
 I_H(t)&=\mathcal I(t)+o_{\Pr}(\sqrt n).
 \end{split}
\end{equation}

\paragraph{Comparison from the empty configuration.}
First we claim $h_i^D(s)\ge h_i^L(s)-O_{\Pr}(\log n)$ simultaneously for all cuts
and times in question, with the usual initial left pinning. For $y\le r$ this is
exact without an error by height comparison, including $y=0$. Also $D\le L$ in bit
order in this case. For $y>r$, put a target $X'$ initially at $L(0)$ between $L$
and a stationary product of density $y$ denoted by $P$. Here $j(y)>j(r)$,
irrespective of the sign of $1-2y$. Its marks start all zero. The sorted
estimate~\eqref{eq:17} applies from time zero, since it only uses the form of the
two boundary operations. At the right endpoint
\[
 f(s)=M_P(0)-M_L(0)+I_L(s)-I_P(s),\qquad
 \sup_{0\le b\le s\le T_1 n}(f(s)-f(b))\le C\log n
\]
with probability tending to one, uniformly over the indicated times.
Indeed~\eqref{eq:13} on stationary increments gives a tail $Ce^{-c'(\log n+\ell)}$
for an increase exceeding a sufficiently large multiple of $\log n$ over an
integer interval of length $\ell$, with the coefficient of $\log n$ in the
exponent made arbitrarily large. The negative drift permits a small fixed
exponential parameter. A union bound and Poisson tails on unit intervals
then give the claim.

Since $K(0)=f(0)$ and $K$ can decrease only near $f$, we have $0\le f-K\le C'\log
n$ throughout. Meanwhile $f-e=M_P-M_L$ stays above $(y-r)n/2$ by product
concentration. Hence there are no left exceptional deletions, $J_{X'}=J_L$, and
$M_{X'}-M_L=f-K=O(\log n)$. Thus $h^D\ge h^{X'}\ge h^L-O(\log n)$, and $D\le X'$
in bit order. In particular for any suffix the mass of $D$ exceeds that of $L$ by
at most $O(\log n)$ with high probability, in both cases.

The claimed input estimate follows using the fast comparison of \secref{linear}
for the other direction. At the right endpoint $h_n^D=I_D$ is bounded below by
$I_L(t)-M_L(0)-O_{\Pr}(\log n)$. By conservation and product equality
in~\eqref{eq:27} on $[t-\tau,t]$, this is $J_L(t-\tau)+j(r)\tau-rn+o_{\Pr}(\sqrt
n)$. Apply the upper bound~\eqref{eq:27} to $D$ on the same interval using the
input estimate. This proves the second line. In particular
\begin{equation}\label{eq:32}
 h_n^D(t)=h_n^L(t)+o_{\Pr}(\sqrt n).
\end{equation}

\paragraph{Output of the comparison chain.}
If $y>1/2$, $H$ dominates $Z$ in bits, and its right output is squeezed between
$I_Z$ and the reflected fast comparison of \secref{linear}. This proves the last
line of~\eqref{eq:31} there. For $y\le1/2$ pin the initial height of the half
product at $-n$ at cut $n$. The full initial heights dominate this profile, and
both forward rates of $H$ are at least the corresponding half-product rates. Thus
$I_H(t)$ is at least the half-product output, $t/4+o_{\Pr}(\sqrt n)$.

For the upper bound at this end split $[0,t]$ into intervals $[s,2s]$ by
successive halving, stopping with an initial remainder of length between $n^{1/4}$
and $2n^{1/4}$. For each interval run, from time zero, a full chain on the last
$m=\lfloor(s/200)^{2/3}\rfloor$ sites with maximal cut $p,0$ on the left and the
original right clocks. It dominates the restriction of $H$ in bits, so dominates
its output increments. This short model is a ray or a strict interior model. The
upper entrance calculation of \secref{entrance} applies in both cases
by~\eqref{eq:3}--\eqref{eq:5} and the positive-discrepancy argument. In detail,
stop the halving stages there at $z'=m^{1/20}$ in place of the fixed $z$. Since
$160m^{3/2}\le s$, the full chain at time $s$ exceeds its coupled stationary copy
by at most $C\sqrt m\,(z')^{5/3}$ particles except with probability
$C(z')^{-4/3}$. This also bounds the extra output over the next interval.

The stationary increment differs from $s/4$ by at most $C m^{1/2+1/12}$ except
with probability $O(m^{-1/6})$ by~\eqref{eq:6}, whose constant is uniform for
$s/m^{3/2}$ in a compact positive interval by its proof. The errors cost $O(\sum_s
s^{7/18})=o(\sqrt n)$ and the failure probabilities sum to $o(1)$. The initial
remainder costs $O_{\Pr}(n^{1/4})$ by the right attempts. This
completes~\eqref{eq:31}.

To detect excess particles near the exit, fix $m=\lfloor n^{2/3}\rfloor$
and let $M^{\mathrm{end}}$ be the mass on the last $m$ sites.
At the testing time
\begin{equation}\label{eq:33}
 M_D^{\mathrm{end}}=rm+o_{\Pr}(\sqrt n),\qquad M_H^{\mathrm{end}}\ge zm-o_{\Pr}(\sqrt n).
\end{equation}
The upper bound on $D$ was proved by the bit comparison. The lower follows by
subtracting~\eqref{eq:32} from the height comparison at $n-m$, using the product
binomial variance. For $H$ use bit comparison when $y>1/2$, and otherwise use the
half-product height comparison at $n-m$ and the two-sided output estimate just
proved. These arguments only require binomial fluctuations on $m=o(n)$ sites.

\subsection{Where the input difference is largest}\label{maximum}

Number the discrepancies between $D$ and $H$ from the left as in \secref{ranks}.
The initial list has $n$ ranks, so the moving endpoints are $e=J_D-J_H$ and
$f=n-I_H+I_D$. The changes in $e$ come from left creations and deletions. The
right end can only lose ranks. For $t=cn+x\sqrt n$ we have
\begin{equation}\label{eq:34}
 E(t):=\max_{0\le s\le t}e(s)
 =rn+J_L(\tau)-j(r)\tau+o_{\Pr}(\sqrt n).
\end{equation}
Indeed the reflected upper bound~\eqref{eq:27} for the full initial state gives
$J_H(\tau)\le j(r)\tau-rn+o_{\Pr}(\sqrt n)$. For any density $b'$ near $1-r$, with
a stationary product $P$ of this density, height order after pinning at cut $n$
gives
\[
 J_H(s)\ge J_P(s)-(n-M_P(0)).
\]
Here $\beta\ge B(b')$ since $y<1-r$ and we chose the neighborhood small enough. At
$b'=1-r$ use~\eqref{eq:28} for the matching lower bound at $\tau$. Thus $e(\tau)$
already equals the right side of~\eqref{eq:34} to the stated accuracy.

For $b'=1-r+d$ the deterministic upper estimate for $e(s)$ from this comparison
and~\eqref{eq:31} is
\[
 rn+d(ws-n)+d^2s
\]
up to $O_{\Pr}(\sqrt n)$ uniformly on the interval. The centered input
fluctuations of any of the fixed products divided by $\sqrt n$ are tight with
continuous limits along subsequences by~\eqref{eq:13} and the interpolation
argument of \secref{noise}. Taking a sufficiently small fixed $d$ of either sign
shows that outside $|s-\tau|\le\epsilon n$ the maximum is missed with probability
tending to one for every $\epsilon>0$.

Inside use $d=0$. The upper estimate at $\tau$ is sharp to $o_{\Pr}(\sqrt n)$
by~\eqref{eq:28}, and its centered increments divided by $\sqrt n$ vanish in
probability as $\epsilon\downarrow0$ after $n\to\infty$, by that same tightness.
This proves~\eqref{eq:34} without a fluctuation assumption about a random
maximizing time.

\subsection{Coalescence, detection and the Gaussian profile}\label{detection}

For the triple $D\le U\le H$ all initial marks are ones, left creations are zeros
and the right clocks coincide. In particular $f$ is nonincreasing.
Combining~\eqref{eq:31} and~\eqref{eq:34} yields
\begin{equation}\label{eq:35}
 \begin{split}
 f(t)-E(t)
 &=wn-\Delta t+
 \big[J_L(t-\tau)-J_L(\tau)-j(r)(t-2\tau)\big]\\
 &\hspace{10mm}-\big[\mathcal I(t)-j(z)t\big]+o_{\Pr}(\sqrt n),\\
 \frac{f(t)-E(t)}{\sqrt n}&\ \Longrightarrow\ \mathcal N(-\Delta x,\Sigma^2)
 \end{split}
\end{equation}
by~\eqref{eq:30}. We show that the sign of this variable determines the worst-case
distance in the limit.

\paragraph{Upper bound by coalescence.}
If $f(t)<E(t)-b_n$ for $b_n=\lceil\log^2(n+2)\rceil$, the two target extremes
agree except on an event of probability $o(1)$. Indeed at the first maximizing
step of the outer schedule all remaining marks are at ranks above $E(t)$. New
ranks can carry only zero. Apply~\eqref{eq:1} from that step, conditional on the
schedule and past marks, to the final rank $f(t)$. If the rank list ever empties
the ordinary chains already coincide. The maximizing index is chosen from the
outer schedule alone. Given that schedule the omitted directions after this index
are still independent of the past marks. This proves the required upper bound even
for the simultaneous coupling of all initial states.

\paragraph{Lower bound by a suffix test.}
Conversely fix $\lambda>0$ and suppose $f(t)-E(t)>\lambda\sqrt n$. The sorted
estimate of \secref{marks} holds from time zero with $K(0)=0$. It still applies
with only deletions at the right. Since $K$ can increase only within $O(\log n)$
of $e$, we have $K(t)\le E(t)+O(\log n)$ except on a vanishing event. At time $t$
at least $\lambda\sqrt n-O(\log n)$ marks are ones. Moreover all the last
$\lfloor\lambda\sqrt n/2\rfloor$ ranks carry ones with probability tending to one
on this event, meaning that the joint probability of the displayed gap and a zero
among these ranks tends to zero.
To see it, reflect and complement the marks in the $V_i$ bound of \secref{marks}.
In the new numbering a zero in the original list at distance $b_n$ or more above
$K$ produces $V_i\ge(\theta^{-1}-1)\theta^{-b_n+1}$ at a corresponding reflected
rank. Union over at most $n$ active ranks given the schedule. This tests the
random $K$ inside $V_i$ and does not condition on its value.

By~\eqref{eq:33} there are at least $(z-r)m/2$ outer disagreements on the suffix
with high probability. Thus on the event $f(t)-E(t)>\lambda\sqrt n$ the full
target has suffix mass at least $rm+\lambda\sqrt n/3$ except with probability
$o(1)$. Under stationarity the probability of this test tends to zero.

To see this, fix $T_1>2c$ and couple a stationary copy to $D$ by
the same arrows up to a second deterministic time $t'=2cn$. We
repeat the one-sided comparisons at $t'$. On $[t'-\tau,t']$,
\eqref{eq:27} gives
$I_D(t')\le J_D(t'-\tau)+j(r)\tau-rn+o_{\Pr}(\sqrt n)$.
The uniform input comparison and~\eqref{eq:30} bound this by
$j(r)t'-rn+O_{\Pr}(\sqrt n)$. The lower comparison for $H$ in
\secref{capacity} gives $I_H(t')\ge j(z)t'-O_{\Pr}(\sqrt n)$,
using only the deterministic-time estimate when $z=1/2$.
Finally $E(t')\ge e(\tau)=rn+O_{\Pr}(\sqrt n)$ by the estimates
at $\tau$ in \secref{maximum}. Hence
$f(t')-E(t')\le wn-2c\Delta n+O_{\Pr}(\sqrt n)
=-wn+O_{\Pr}(\sqrt n)$.
The same schedule argument with~\eqref{eq:1} couples every start
to $D$ by $t'$ with high probability. The bit upper comparison
for $D$ then bounds the suffix by a product count with fluctuations
$O_{\Pr}(n^{1/3})$ and the logarithmic rank error, proving the claim
by stationarity. Only deterministic-time comparisons were used at
$t'$, independently of the fixed-$x$ profile.

The suffix test bounds TV from below, and simultaneous agreement bounds it from
above. Taking limits in~\eqref{eq:35}, then sending $\lambda\downarrow0$,
gives~\eqref{eq:22} by continuity. Monotonicity of $d_n$ and strict decrease of
the limiting profile give the quantile expansion by evaluating just to either side
of the limiting quantile. In particular for any two distinct fixed tolerances the
difference of mixing times has a nonzero leading term of order $\sqrt n/v$.
Reflection gives every assertion in high density.
This proves Theorem~\ref{pure}.

\section{Finite-chain verification}\label{finite}

Finite chains allow direct tests of the stationary weights, current
identities, transpose relation and local rank updates. They also
permit bounds on the spectral gap and on total variation maximized
over all words. We report these calculations in physical units.
The program \texttt{verify.py} uses only the Python standard library.
Its fifteen rate tuples cover both rays, the triple point, the strict
interior, the pure phases and coexistence with both equal and unequal
reservoir rates. For each tuple the program treats $1\le n\le8$.
It isolates the larger boundary roots by integer square roots and
rational intervals, checks the phase inequalities, the inverse formulas
where defined and exact ties. The two reservoir channels remain
distinct at $n=1$.

The calculations cover 120 chains, 7,650 stationary word weights,
75 pairing kernels through $n=5$, and 1,440 worst-case TV enclosures
including time zero. The program also checks 20,162 pairs of position
and label generators through six labels for the commutation used in
\secref{characteristic}. It checks 4,600 rank averages and boundary updates through
seven ranks at $\theta=1/2,3/10$ for the comparison in \secref{marks}.

\subsection{Stationarity and the pairing}

With the empty word normalized to one, the matrices
of \secref{current} satisfy $pDE-qED=v(D+E)$ in physical units, with right sides $v$ in the two
boundary relations. Write $m_{ij}=\langle (e')^i d^j\rangle$. To determine a
diagonal of total degree $i+j$ for $i\ge1$, the equations are
\[
 \begin{aligned}
 \alpha m_{ij}-\gamma\theta^{i-1}m_{i-1,j+1}
 &=(v-\alpha+\gamma)m_{i-1,j}
    +\gamma(1-\theta^{i-1})m_{i-2,j},\\
 \beta m_{i-1,j+1}-\delta\theta^j m_{ij}
 &=(v-\beta+\delta)m_{i-1,j}
    +\delta(1-\theta^j)m_{i-1,j-1}.
 \end{aligned}
\]
Terms with missing indices and zero coefficients contribute zero.
The program compares all overlapping determinations. Normal ordering
gives each word weight, and their sum is the
exact rational partition function $Z_n$. The independent generator check verifies
positivity, the full stationary equation and flux $v Z_{n-1}/Z_n$ at every cut.
For the kernel of~\eqref{eq:8} the equal-letter subword is symmetric
in the two words, so the row check also proves the column marginal.
The symmetry of the kernel times the uniformization matrix verifies
the intertwining through $n=5$.

This particular empty-word normalization can become singular for other rate tuples
when $\alpha\beta=\gamma\delta\theta^{i+j-1}$. The numerical routine checks its
determinant and is used only on nonsingular examples. The analytic treatment of
coexistence, of both pure phases and of the critical rays places no such exclusion
on the target rates.

\subsection{Bounds on the spectral gap}
The gap is the minimum of the real parts of the nonzero eigenvalues of $-L$,
without assuming reversibility. There is a convenient rational certificate. Write
$R=M\,\mathrm{Id}+D_0 L$ for the integer matrix of clock counts, where $D_0$ is
the common rate denominator and $M$ its row sum. For a strictly increasing
function $f$ consider all one-bit upward edges and set
\[
 l=\min_{x\prec y}\frac{Rf(y)-Rf(x)}{f(y)-f(x)},\qquad
 h=\max_{x\prec y}\frac{Rf(y)-Rf(x)}{f(y)-f(x)}.
\]
Here the extrema run just over those edges. Then
\[
 \frac{M-h}{D_0}\le \mathrm{gap}\le \frac{M-l}{D_0}.
\]
In fact $R$ preserves the cone of increasing functions. Iterating gives edge
increments of $R^k f$ between $l^k$ and $h^k$ times the increments of $f$, since
$l\ge0$. The exponential series transfers the bounds to $P_t f$.

Every real function has differences bounded above and below by a finite multiple
of those of $f$ on the edges, and any two states are connected by such edges with
either orientation. This bounds the semigroup on functions modulo constants by a
constant times $\exp(-(M-h)t/D_0)$. The lower estimate for $P_t f$ prohibits a
strictly faster exponential rate than $(M-l)/D_0$, since in finite dimension
Jordan factors are polynomial. These two statements prove the certificate. Rounded
power iteration only searches for a test function. The final comparisons use
integers, with gap interval width at most $10^{-12}$.

Table~\ref{examples} gives selected values for $n=8$. The next
subsection describes the enclosures for the last two columns.

\begin{table}[htbp]
\centering
\caption{Stationary current, real-part gap and worst-case distance on
eight sites, rounded to eight decimal places. The scaled rates are
$D_0(p,q,\alpha,\beta,\gamma,\delta)$. Particle-hole reflection
gives the same values for ray-R, HD and HD-shock as for ray-L, LD and
LD-shock, respectively.}
\label{examples}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcrrrrr@{}}
\toprule
Case & $D_0$ & Scaled rates & Current & Gap & $d_8(8)$ & $d_8(32)$\\
\midrule
MC & 20 & $(20,6,12,14,2,2)$ & 0.19841922 & 0.11096481 & 0.50656237 & 0.03381711\\
ray-L & 20 & $(20,6,11,14,4,2)$ & 0.18670751 & 0.10794801 & 0.54131669 & 0.04271456\\
triple & 20 & $(20,6,11,9,4,2)$ & 0.17500000 & 0.08765978 & 0.53263812 & 0.05956833\\
LD & 20 & $(20,6,5,12,2,2)$ & 0.14509900 & 0.08771632 & 0.75477587 & 0.12920712\\
LD-shock & 12 & $(12,3,3,4,1,1)$ & 0.14551366 & 0.05457191 & 0.71783022 & 0.20203387\\
LD-crit & 4 & $(8,4,1,2,0,0)$ & 0.18370885 & 0.08598419 & 0.77163999 & 0.13572673\\
coex & 20 & $(20,6,5,5,2,2)$ & 0.12779748 & 0.04789263 & 0.64029050 & 0.17964865\\
coex-asym & 12 & $(12,3,4,5,2,4)$ & 0.14743590 & 0.06495945 & 0.55710033 & 0.10577737\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Total variation at finite times}
The exact curve for each finite generator is given for all real $t\ge0$ by
\begin{equation}\label{eq:36}
 \frac12\max_x \sum_y
 \left| e^{-Mt/D_0}\sum_{k=0}^\infty
       \frac{(t/D_0)^k}{k!} (R^k)_{xy}-\pi_n(y)\right| .
\end{equation}
We enclose it without Monte Carlo error. For a starting time $t_0\le1/8$, clear
denominators in the truncated series, sum integer matrices, then normalize by the
common row sum. At degree $k$ with $\mu=Mt_0/D_0<k+2$, the omitted probability is
at most $\mu^{k+1}/((k+1)!(1-\mu/(k+2)))$ by the term ratios. Conditioning on the
retained indices gives at most twice this error in maximum row $\ell^1$ norm.

Flooring entries to multiples of $2^{-b}$ adds at most $2^n2^{-b}$ and gives a
substochastic matrix. Squaring and flooring propagate the error bound by $E\mapsto
2E+2^n2^{-b}$ by submultiplicativity. The integer packing used for matrix
multiplication reserves more bits than the maximum entry of any product, so no
carry crosses an entry. The maximum over rows in~\eqref{eq:36} has error at most
$E/2$.

The TV enclosure covers the maximum over all initial words. The
reported candidate maximizes the rounded scores and can differ
from an exact maximizer. The sweep uses $b=80$ at times
$0,1/8,1/4,\ldots,128$ with
successive positive times doubled. All TV interval widths are below $10^{-15}$
before outward decimal printing. An additional scalar check compares the one-site
result with a floating-point exponential.

The mixing limits, the uniform estimates in $n$, the strict covariance
inequality and the passage from a mass limit to total variation are
analytic results. The finite computations test the stated identities and
enclosures for the listed cases only.

\section*{Author contributions and use of AI}
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}